\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathtools,amssymb,microtype}
\usepackage[width=153mm,height=231mm,headheight=14pt]{geometry}
\usepackage{booktabs,enumitem,tikz}
\usetikzlibrary{arrows.meta}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The complexity of intuitionistic modal logic by modal depth},
  pdfauthor={Prepared for Anupam Das by ChatGPT},
  pdfkeywords={intuitionistic modal logic, modal depth, computational complexity,
    uniform interpolation, finite model property},
  pdfsubject={IK, IK4, IS4 and bounded intuitionistic propositional interpolation}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em,itemsep=2pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.7em,itemsep=2pt,topsep=4pt}
\newcommand{\IK}{\mathsf{IK}}
\newcommand{\IKF}{\mathsf{IK4}}
\newcommand{\ISF}{\mathsf{IS4}}
\newcommand{\IPL}{\mathsf{IPL}}
\newcommand{\Tower}{\mathsf{TOWER}}
\newcommand{\PTower}{\Tower_{\mathrm{poly}}}
\newcommand{\tow}{\operatorname{tow}}
\newcommand{\PS}{\mathsf{PSPACE}}
\newcommand{\ES}{\mathsf{EXPSPACE}}
\newcommand{\DS}{\mathsf{DSPACE}}
\newcommand{\DT}{\mathsf{DTIME}}
\newcommand{\Val}{\mathsf{Val}}
\newcommand{\Round}{\mathsf{Round}}
\newcommand{\ex}[1]{2_{#1}}
\newcommand{\md}{\operatorname{md}}
\newcommand{\subf}{\operatorname{Sub}}
\newcommand{\bx}{\Box}
\newcommand{\di}{\Diamond}
\newcommand{\V}{\Vdash}
\newcommand{\nv}{\nVdash}
\newcommand{\ip}{\vdash_{\IPL}}

\newcommand{\up}{\mathord{\uparrow}}
\newcommand{\dn}{\mathord{\downarrow}}

\newcommand{\step}{\mathsf{Step}}

\newcommand{\eqtest}{\mathsf{Eq}}
\newcommand{\nexttest}{\mathsf{Next}}
\newcommand{\blank}{\mathord{\ast}}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\tikzset{ord/.style={-{Stealth[length=1.7mm]},line width=.55pt},
         rel/.style={-{Stealth[length=1.7mm]},dashed,line width=.6pt},
         point/.style={circle,fill=black,inner sep=1.45pt}}
\title[The complexity of intuitionistic modal logic]{The complexity of intuitionistic modal logic\\ by modal depth}
\author[Intuitionistic modal logic by modal depth]{Prepared for Anupam Das by ChatGPT}
\makeatletter
\renewcommand{\@setauthors}{%
  \par\vskip 12pt\begingroup\centering
  \normalsize\authors\par
  \endgroup\vskip 12pt}
\makeatother
\date{31 December 2026}
\thanks{Anupam Das, School of Computer Science, University of Birmingham, UK}
\thanks{Research draft. The declaration on AI use follows Section~\ref{sec:end}.}
\begin{document}
\begin{abstract}
We investigate how modal nesting affects validity in the
Fischer Servi--Simpson logic $\IK$ with both modalities. We prove
$d$-$\ES$-completeness at each fixed modal depth $d\ge0$ under
polynomial-time reductions. At unrestricted depth we obtain
$\Tower$-completeness for both conventions in the literature,
with polynomial heights and polynomial-time reductions, or with
elementary heights and elementary reductions. The upper bound
uses a search over finite labelled trees. Preserving one distinguished
path during pruning saves one exponential in space. For the lower
bound, the intuitionistic order records successive moves in a tiling
game. A second game computes the incoming carries for addition of
one. A single modal layer then selects both a position and its successor. For fixed $d\ge1$ the resulting worst-case minimum
countermodel size is $\ex{d+1}(\Theta_d(n))$, where $n$ counts distinct
subformulas. Both tower lower bounds transfer to $\IKF$ and $\ISF$
at depth two. Finally, we characterise bounded rounds of propositional
uniform interpolation by validity in $\IK$ and give depth-two $\IKF$
formulas requiring doubly exponentially many rounds. We formalise
the results in Lean, including the time and space bounds for indexed
subformula tables and the machine bounds on binary inputs.
\end{abstract}
\maketitle

\section{Introduction}

Classical modal $\mathsf K$ and intuitionistic propositional logic ($\IPL$)
each have a $\PS$-complete validity problem~\cite{Ladner,Statman}.
How costly is their interaction in intuitionistic modal logic?
In the semantics of $\IK$, a formula of modal depth $d$ can follow
at most $d$ modal edges along any branch of its evaluation. Between
two modal steps an implication can inspect the entire intuitionistic
future. Moreover, a move into the future at either endpoint of a
modal edge must admit a compatible move at the other endpoint.
We exploit these two requirements to account for an additional
exponential in space at each level of modal nesting.

Put $\ex0(n)=n$ and $\ex{k+1}(n)=2^{\ex k(n)}$. Write $\Val_d(L)$
for validity in $L$ restricted to formulas of modal depth at most $d$.
We omit the subscript for unrestricted validity. Two conventions
for tower complexity are useful here. Write $\Tower$ for the class
with elementary heights of Schmitz~\cite{Schmitz}, and $\PTower$
for the class with polynomial heights used by Laroussinie and
Markey~\cite[Appendix~A]{LM}. Section~\ref{sec:prelim} gives the
precise definitions.

\begin{theorem}\label{th:main}
For each fixed $d\ge0$, $\Val_d(\IK)$ is $d$-$\ES$-complete under
polynomial-time many-one reductions. At unrestricted depth $\Val(\IK)$
is $\PTower$-complete under polynomial-time many-one reductions and
$\Tower$-complete under elementary many-one reductions. The same
statements hold for nonvalidity.
\end{theorem}

At $d=0$ we recover the $\PS$-completeness of intuitionistic
propositional logic~\cite{Statman} by expanding a small game. For the quantitative statement let $n$ count
distinct subformulas. An atom counts as one symbol, independently
of its index, in statements about formula length in symbols.

\begin{theorem}\label{th:sizes}
On the indexed subformula table of a formula of modal depth $d$,
there is a deterministic time bound
$\ex{d+1}(O(n))$ and a countermodel bound of the same order.
There is a deterministic space bound $\ex d(O(n))$ for $d\ge1$,
and a polynomial space bound for $d=0$. At positive depth the same
computation attains both resource bounds. The constants in these
upper bounds are uniform in $d$. For each fixed $d\ge1$ there are nonvalid
formulas of depth exactly $d$ and length $O_d(m)$ symbols such that
the cone above every refuting point contains an antichain of at least
$\ex{d+1}(m)$ points in its intuitionistic order.
\end{theorem}

Transitivity changes the role of the depth parameter. A single box
can impose a definition at every point reached by a nonempty sequence
of modal steps interspersed with intuitionistic extensions.

\begin{theorem}\label{th:transitive}
For $L\in\{\IKF,\ISF\}$ the problem $\Val_1(L)$ is $\ES$-complete.
For every fixed $d\ge2$, $\Val_d(L)$ and $\Val(L)$ are polynomial-time
interreducible. Both are $\PTower$-hard under polynomial-time
reductions and $\Tower$-hard under elementary reductions. The same
classifications hold for nonvalidity. There is no elementary bound
on finite countermodel size at depth two for either logic.
\end{theorem}

The upper complexity bounds for the two transitive logics remain unresolved here.
A different parameter does give an exact hierarchy. In
Section~\ref{sec:rounds} we define a sequence of IPL formulas $E_r$
over names for modal subformulas. For both $\IK$ and $\IKF$, the test
at round $r$ is polynomial-time interreducible with $\Val_r(\IK)$,
uniformly for unary $r$. For $\IK$ the modal depth suffices as a round
budget. For $\IKF$ we give a reduction to depth two preserving
\emph{each} round and a family requiring exactly $2^{2^n}+n-1$ rounds.
The latter bound concerns this particular iteration.
Table~\ref{tab:summary} summarises the classifications.

\begin{table}[ht]
\caption{Validity and the bounded IPL test. Each $\Tower$ entry
holds also for $\PTower$. Reductions take elementary time for
$\Tower$ and polynomial time in all other cases. An asterisk
indicates polynomial equivalence to full validity in the respective
logic. In the last row the round budget is given in unary.}\label{tab:summary}
\centering\small
\begin{tabular}{@{}llll@{}}
\toprule
Parameter & $\IK$ depth & $\IKF,\ISF$ depth & $\IK,\IKF$ rounds\\
\midrule
$0$ & $\PS$-complete & $\PS$-complete & $\PS$-complete\\
$1$ & $\ES$-complete & $\ES$-complete & $\ES$-complete\\
Fixed $d\ge 2$ & $d$-$\ES$-complete & $\Tower$-hard$^{\ast}$ &
$d$-$\ES$-complete\\
Unbounded & $\Tower$-complete & $\Tower$-hard & $\Tower$-complete\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Relation to previous work}
The semantics used here follows the tradition of Fischer
Servi~\cite{FS}, Plotkin and Stirling~\cite{PS}, and
Simpson~\cite{Simpson}. Simpson established decidability and the
finite model property for $\IK$. In particular, his proof that there
are only finitely many relevant contexts up to mutual comparison
already contains a recursive counting argument
\cite[Proposition~7.3.6 and \S8.2]{Simpson}. Our path lifting argument for profiles follows his tree lifting
lemma~\cite[Lemma~8.1.3]{Simpson}. The further issue for the space bound is how much information
one must keep \emph{within} each class of mutually comparable trees.
Lemma~\ref{lem:prune} answers this by retaining a path to the node at
which a request is witnessed.

Gao and Olivetti~\cite{GO} give an $\ES$ upper bound for the related
logic $\mathsf{FIK}$ and discuss the possibility that the complexity
of $\IK$ is nonelementary. The distinction between the two frame
conditions in Section~\ref{sec:prelim} matters here.
In particular, the lower bound uses the ability to lift a change
at the target back to a change at the source. It therefore does
not follow from the reduction that the same lower bound holds
with forward confluence alone.

Nested and labelled calculi provide two proof-theoretic approaches
to these logics~\cite{Strassburger,MMS}. The study of $\ISF$ by
Girlando et al.~\cite{GKMM} was followed by a treatment of both
$\ISF$ and $\IKF$ using loop rules~\cite{GKMS}. For $\IKF$, Piazza
uses Kruskal's theorem to control nested proof search~\cite{Piazza},
while Fern\'andez-Duque applies a model-theoretic selection
argument~\cite{FD}. The lower bounds in Section~\ref{sec:trans}
depend only on the frame semantics. In particular, they apply
independently of the choice of decision procedure.

The iteration in Section~\ref{sec:rounds} uses Pitts's uniform
interpolation theorem for $\IPL$~\cite{Pitts}. We count applications
of a specified simultaneous update. The cost of constructing a
particular representation of an interpolant plays no part in this
measure. Appendix~\ref{app:upper} uses Lyndon interpolation for
$\IPL$~\cite{Kurahashi} to control the signs of the modal names
in the update.

\subsection{Proof strategy}

The upper and lower bounds use the two frame conditions in opposite
ways. In Section~\ref{sec:upper} a finite diagram moves along with
one distinguished point. A map witnesses that the labels can change
simultaneously. We keep the path to the distinguished point and prune the other
branches. This permits a search through one class of diagrams at a time.

For hardness we need a short formula imposing many requirements at
the \emph{same} future. At a modal successor, choose the index of
one requirement by a sequence of intuitionistic moves. Lift the
completed choice back to the source by \eqref{B}, keeping a flag
false so that a new selection is possible. Earlier requirements
persist. The size of the formula depends on the description of a
selection, even when the proof of correctness repeats the selection
an enormous number of times.

The square game in Section~\ref{sec:game} needs an additional
feature. One must compare a chosen cell with its neighbours.
Suppose the columns are indexed by binary words. As the bits of a
word are played from low to high, a second player supplies the
incoming carry for addition of one. A single completed play now
describes both a column and the next column. The positions of this
play can again be indexed by words. Iterating this observation costs
one modal level per exponential, with just one recursive subformula
at each level.

Section~\ref{sec:syntax} gives the rules of play and the first level.
Sections~\ref{sec:extract} and~\ref{sec:construction} give the recursive
selection and the countermodels. Section~\ref{sec:count} proves the
size and uniformity bounds. Section~\ref{sec:trans} treats transitivity.
Section~\ref{sec:rounds} relates the number of interpolation rounds
to modal depth. Section~\ref{sec:lean} describes the formalisation. The bounds on the iteration in
Appendices~\ref{app:upper}--\ref{app:exact} are independent of the
square-game reduction.

\section{Preliminaries}\label{sec:prelim}

\subsection{Frames and forcing}
Formulas are built from a countable supply of letters using
$\bot,\land,\lor,\to,\bx,\di$. We use $\top=\bot\to\bot$ and
the usual abbreviations for negation and equivalence.
The modal depth $\md(A)$ is the largest number of modalities on
a branch of the syntax tree of $A$. Write $\subf(A)$ for the set of
its subformulas.

A frame $(W,\le,R)$ consists of a nonempty set, a preorder and a
binary relation. For each $xRy$ require
\begin{align}
  x'\ge x &\ \Longrightarrow\ \exists y'\ge y\ (x'Ry'),\tag{F}\label{F}\\
  y'\ge y &\ \Longrightarrow\ \exists x'\ge x\ (x'Ry').\tag{B}\label{B}
\end{align}
A valuation assigns upward closed sets to letters. Write $x\V A$
for forcing and $x\nv A$ for its failure. In addition to the usual
intuitionistic clauses we have
\begin{align*}
 x\V\di A &\iff \exists y\ (xRy\ \land\ y\V A),\\
 x\V\bx A &\iff \forall x'\ge x\ \forall y\ (x'Ry\ \Longrightarrow\ y\V A).
\end{align*}
In particular $x\nv A$ does not assert $x\V\neg A$. Forcing persists
along $\le$, by \eqref{F} for diamonds. We call $\up x=\{v:x\le v\}$
the cone at $x$. A future may be the point itself. Validity on all
these frames defines $\IK$. For $\IKF$ require $R$ transitive, and for
$\ISF$ require it reflexive and transitive. The two lifts are preserved
by unions and compositions of relations satisfying them on the same
preorder.

\begin{lemma}[Copying along an edge]\label{lem:copy}
Let $Y$ be a letter. At $w$ impose, for each paired source and target
letter $p,q$, the two formulas
\begin{equation}\label{eq:copy}
     p\to\bx(Y\to q),\qquad \di(Y\land q)\to p .
\end{equation}
If $w\le x$, $xRy$ and $y\V Y$, then $x$ and $y$ agree on every
propositional formula in the paired letters under the indicated renaming.
\end{lemma}
\begin{proof}
The two formulas give equality on letters. For implication, a
counterexample at a future of one endpoint lifts to the other by
\eqref{F} or \eqref{B}. The hypotheses still hold there by persistence.
Induction on formulas proves the claim.
\end{proof}

A monotone map $p:X\to Z$ of preorders is \emph{bounded} if
$p(\up x)=\up p(x)$ for all $x$. On pulling a valuation back along
$p$, IPL forcing is preserved and reflected, by the same induction.
The graph of a bounded map and its converse satisfy both lifts.

\subsection{Resource conventions}
Write $\tow(h)=\ex h(1)$. For $d\ge0$ put
\begin{align*}
 d\text{-}\ES&=\bigcup_p\DS(\ex d(p(n))), \\
 \PTower&=\bigcup_p\DT(\tow(p(n))), &
 \Tower&=\bigcup_e\DT(\tow(e(n))).
\end{align*}
Here $p$ ranges over polynomials and $e$ over elementary functions.
In particular $0$-$\ES=\PS$. Cofinal choices are
$p(n)=(n+2)^k$ and $e(n)=\ex j(p(n))+1$ with $j,k$ constant.
Indeed, one may increase $k$ to cover any finite set of exceptional
lengths, and an elementary computation has a fixed-height
exponential bound on its output length. Even with binary output,
one further exponential bounds its numerical value.

We use polynomial-time many-one reductions for $d$-$\ES$ and
$\PTower$, and elementary-time many-one reductions for $\Tower$.
For example, reducing a language in $\PTower$ to a problem
presented with an explicit unary height requires keeping that
height polynomial in the original input length. A separate
reduction for each fixed height would give no such control.

For comparison with the fast-growing hierarchy of
\cite[\S\S2.2 and 3.1.1]{Schmitz}, let $F_0(x)=x+1$ and
$F_{i+1}(x)=F_i^{x+1}(x)$, with superscripts denoting iteration.
Then $F_1(x)=2x+1$ and $F_2(x)=(x+1)2^{x+1}-1$. We have
\begin{equation}\label{eq:towercompare}
 \ex k(x)\le F_2^k(x)\le\ex{2k}(x+3),\qquad
 \tow(x)\le F_3(x)\le\tow(3x+2).
\end{equation}
Indeed, for $y\ge\max(x,3)$,
$2^x\le F_2(x)\le 2^{2y+1}\le\ex2(y)$. Iterating proves the first
pair of bounds. For $x\ge2$ start the upper estimate at $y=\tow(x)$
and iterate $x+1$ times. For the lower estimate start at $1$.
The cases $x=0,1$ follow by evaluation. Thus the fixed iterates of
$F_2$ give exactly the elementary time bounds up to majorisation,
and $\Tower=\bigcup_j\DT(F_3(\ex j(n)))=\mathbf F_3$. In the latter
equality we have used that fixed-height towers over $n$ are cofinal
among elementary functions. In particular, arbitrary bounded
majorants can be replaced by explicit computable ones.

Our machines have a single one-sided tape and finite control.
The initial tape contains a binary word at the origin followed by
blanks. At each step the state and scanned symbol determine the
new state, the symbol written and the head movement. Moving left
of the origin is illegal. We require a first halt on every input
and charge all transitions up to that halt. Space $s$ permits
visits to positions $0,\ldots,s$, including the final position.
A transducer leaves its word on a designated output track, blank
elsewhere, with the head back at the origin. A reduction from $L$
to $K$ uses one such transducer for all binary words $w$ and
satisfies $w\in L$ iff its output belongs to $K$. The output
length is at most $|w|+t+1$ after $t$ steps, even allowing reuse
of the input track. Interchanging the two halting outcomes of a
decider proves closure under complement.

We spell out one implementation convention used throughout the
proofs. A fixed finite number of bit stacks can be stored on parallel
tracks with their tops at the origin. The control reads the column
of top bits, including an empty marker, and pushes or pops on one
stack. A sweep to the first blank on that track and back implements
the edit. In a push the displaced bit travels right, and in a pop
the next bit travels left. A temporary mark identifies the origin.
Thus $t$ edits on stacks of length at most $s$, including the input
stack, take at most $(2s+3)t$ transitions within space $s$.
This also implements output by designating one stack.
Sequences, branches and loops with a finite program text use only
finite control. In particular we may scan, copy and compare words
and run nested bounded loops over their positions in polynomial time.
A variable-depth search uses an explicitly stored list of records.

Formulas use prefix tree syntax. Three-bit tags, numbered from
zero, denote an atom, $\bot,\land,\lor,\to,\bx,\di$, in that order.
An atom's index follows its tag. Write the binary digits starting
with the low bit, each preceded by a zero, with a final one as
terminator. Zero has no digits and positive indices end in a
nonzero digit before the terminator. Both validity and nonvalidity
reject malformed words. On a depth-restricted problem both also
reject formulas exceeding the given depth. A change of polarity
therefore includes a syntax check.

The sharper estimates in Theorem~\ref{th:sizes} take as input the
indexed table of distinct subformulas after parsing and renumbering.
The table consists of an array of $n$ rows, a list of their addresses
and a root address. A row gives the constructor, up to two child
addresses and the modal depth. Distinct atoms have distinct addresses.
No atom name is needed by the search. The depth of the query is
less than $n$, since it has subformulas of every smaller depth.
In particular, $n$ need not count occurrences in the unfolded tree.

Time on this input counts transitions of an indexed machine. Each
instruction inspects a bounded number of fields, including indexed
row reads, tests tags or compares integers, and builds a bounded
number of records by linking existing data. The counters use unit
increments and decrements. A label is a list of addresses. Membership
is a scan, with a separate comparison at each link. Space counts
live words, including the input, counters, suspended enumerations and
return stack. Section~\ref{sub:indexed} gives an upper bound even
when shared records are counted at every occurrence. We give
separate bounds for the binary languages.

\section{Searching finite labelled trees}\label{sec:upper}

Fix a depth bound $d$ and a finite subformula-closed stock $S$
containing the query $A$, where $\md(A)\le d$. Write $n=|S|$ and
$S_i=\{B\in S:\md(B)\le i\}$. In the indexed estimates we take
$S=\subf(A)$ and $d=\md(A)$. A slightly more general choice will
be useful on binary inputs.

\subsection{Diagrams and requests}
A diagram of remaining depth $i$ consists of a root labelled by a
subset of $S$ and, if $i>0$, a \emph{set} of diagrams of remaining
depth $i-1$ as children. A node is an occurrence in the unfolded
tree. At a node $u$ of remaining depth $j$ the label $\ell(u)$
stores bits for all of $S$, but truth is required only on $S_j$.

A map $f:T\to U$ between diagrams of the same remaining depth takes
root to root, takes immediate edges to immediate edges, and satisfies
$\ell(u)\subseteq\ell(f(u))$. Write $T\preceq U$ if a map exists.
Different children may have the same image. Equivalently, compare
the root labels by inclusion and require each source child to be
dominated by some target child, recursively. More generally, to
require $f(u)=v$, the two root paths must have the same length and
the subtree at each point of the first path must be dominated by
the subtree at the corresponding point of the second. Sufficiency
follows by using the prescribed path and choosing the maps on
all other branches independently.

\begin{definition}\label{def:requests}
A diagram is \emph{locally correct} if at every node $u$ of remaining
depth $j$ the following conditions hold for formulas in $S_j$.
\begin{enumerate}
\item $\bot$ is absent. Membership of conjunctions and disjunctions
is given by their usual local truth tables.
\item If $B\to C$ and $B$ belong to $\ell(u)$ then $C\in\ell(u)$.
\item $\di B\in\ell(u)$ iff some child of $u$ has $B$ in its label.
\item If $\bx B\in\ell(u)$ then every child of $u$ has $B$ in its label.
\end{enumerate}
Each implication or box in $S_j$ missing from $\ell(u)$ gives a
\emph{request}. A witness consists of a target diagram $U$ and a map
$f:T\to U$ meeting the corresponding requirement
\begin{align*}
 B\to C &\qquad B\in\ell(f(u)),\quad C\notin\ell(f(u)),\\
 \bx B &\qquad B\notin\ell(v)\text{ for some child }v\text{ of }f(u).
\end{align*}
\end{definition}

Start with all diagrams of remaining depth $d$. In each pass retain
the locally correct diagrams whose requests all have witnesses in
the previous family. The finite decreasing sequence stabilises at
the greatest family $\mathcal G$ of locally correct diagrams closed
under requests. A diagram may witness one of its own requests.

\begin{lemma}\label{lem:survive}
$A$ is nonvalid in $\IK$ iff some member of $\mathcal G$ omits $A$
at its root.
\end{lemma}
\begin{proof}
For any nonempty family of locally correct diagrams closed under
requests form a model on pairs $(T,u)$ of a diagram in the family
and a node in that diagram. Set
\begin{align*}
 (T,u)R(U,v)&\iff T=U\text{ and }v\text{ is a child of }u,\\
 (T,u)\le(U,v)&\iff \text{some map }f:T\to U\text{ takes }u\text{ to }v.
\end{align*}
The second relation is a preorder by identity and composition.
A map witnessing a move of the parent supplies a move of the child,
and a map witnessing a move of the child supplies a move of the
parent. This proves both lifts. Value atoms by their labels.
Induction on $B\in S_j$ at a node of remaining depth $j$ gives
\[
                    (T,u)\V B\quad\Longleftrightarrow\quad B\in\ell(u).
\]
For an implication or box in the label, use label inclusion and
local correctness at each future. For either formula absent from
the label use the corresponding request. The other cases are local.

Conversely, in any model let $\lambda(x)=\{B\in S:x\V B\}$.
Define the \emph{profile} of a point $x$ by
\[
 P_0(x)=(\lambda(x),\varnothing),\qquad
 P_{i+1}(x)=(\lambda(x),\{P_i(y):xRy\}).
\]
All realised child profiles are included. Persistence and \eqref{F}
give $P_i(x)\preceq P_i(x')$ whenever $x\le x'$, by induction on $i$.
Each path in $P_d(x)$ is realised by a chain of actual $R$-steps
starting at $x$, since the set of possible next profiles is determined
by the current profile. This gives local correctness.

Take a request at the end of such a path and choose a future of its
last point witnessing failure of the implication or having an
offending successor for the box. Lift that future backwards along
the path by \eqref{B}, as in the tree lifting argument
of~\cite[Lemma~8.1.3]{Simpson}. Domination holds at every corresponding
pair of profiles on the two paths. The prescribed-image criterion
gives a witness map into the new root profile. In the box case the
offending successor is among the children of the new endpoint.
Thus the family of all $P_d(x)$ is closed under requests. A point
refuting $A$ yields a surviving diagram.
\end{proof}

\subsection{Counting and running time}
Let $T_i$ count possible diagrams of remaining depth $i$, and $K_i$
bound the number of nodes of any one such diagram. We may take
\begin{equation}\label{eq:treecount}
\begin{aligned}
 T_0&=2^n,& T_{i+1}&=2^{n+T_i},\\
 K_0&=1,& K_{i+1}&=1+T_i K_i .
\end{aligned}
\end{equation}
The first recurrence chooses a label and a subset of the previous
universe. The second counts one root and at most $T_i$ child trees.
Write $P_i^*=T_i K_i$. Then $P_{i+1}^*=(1+P_i^*)2^{n+T_i}$ and
\begin{equation}\label{eq:historybound}
                  2P_i^*+n+2\le\ex{i+1}(n+3).
\end{equation}
Indeed this holds at zero. At the next step use
$2P_{i+1}^*+n+2\le4P_{i+1}^*\le 2^{2+P_i^*+n+T_i}$
and $T_i\le P_i^*$. Hence the model of Lemma~\ref{lem:survive}
has at most $\ex{d+1}(n+3)$ worlds.

Enumerate the diagrams bottom up, sharing children by reference.
To enumerate subsets of a list, first enumerate the subsets omitting
its head, then add a copy of each with the head prepended.
At level $i+1$ form the child subsets just once and take their
product with the label list. This construction uses time polynomial
in $P_d^*+n+d+1$. The same holds for a deletion pass. In a recursive
domination test, each pair of nodes of the two unfolded trees is
visited at most once, since the pair of parents is unique. For a
request, scan all target diagrams and possible image nodes and
test domination along the paths. This adds only polynomial factors.
There are at most $T_d$ passes with a change. The degree of the
resulting polynomial is independent of $d$. By \eqref{eq:historybound}
the time is at most $\ex{d+1}(c(n+4))$ for some absolute $c$.

\subsection{Pruning with a distinguished path}
Two diagrams are equivalent if they map into one another. Their
classes form a partial order. The class of $T$ of positive remaining
depth is determined by
\begin{equation}\label{eq:code}
  \left(\ell(\mathrm{root}(T)),\
  \dn\{[T_v]:v\text{ a child of the root}\}\right),
\end{equation}
where $T_v$ is the subtree at $v$ and the downward closure is
taken in the order of child classes. Comparison of classes is
inclusion in both coordinates, by independence of the child maps.
At depth zero we just retain the label. A strictly increasing chain
of root classes has length at most
\[
 H_0=n+1,\qquad H_{i+1}=n+1+T_i,
\]
at the respective depths, by counting strict increases of bits.

Ordinary pruning keeps one representative of each maximal child
class at every node. The result is determined up to isomorphism by
the root class, by induction using \eqref{eq:code}. This operation
can remove the only child witnessing failure of a box. We allow
one exception along a path.

\begin{lemma}\label{lem:prune}
Choose a path from the root, possibly of length zero. Retain the
path child at every step, using it to represent its class if maximal,
and retaining it in addition otherwise. Use ordinary pruning
elsewhere. The result is a retract of the original diagram and
preserves local correctness. Restricting elimination to diagrams
of this form preserves Lemma~\ref{lem:survive}. Each class at
remaining depth $i$ has at most $K_i$ such diagrams up to isomorphism.
\end{lemma}
\begin{proof}
Map each deleted subtree into a retained dominating subtree, then
apply the recursive retractions. The composite fixes all retained
nodes. A true diamond losing its witness retains one at the image,
by label inclusion. The other local conditions follow by restriction
and equality of the retained labels.

Take all such prunings of members of a closed family. At a retained
node consider a request in the pruned diagram. Its label is unchanged,
so it has a witness in the original family. In the target, protect
the path to the image of the requesting node for an implication,
and the path to the \emph{offending child} of that image for a box.
Compose the source inclusion, the original witness map and the target
retraction. This witnesses the request in the pruned family. The
root label is preserved, and soundness requires only closure.

Finally, given the root class, specify the sequence of child classes
down the protected path. At each step all other retained classes are
determined by \eqref{eq:code} and their trees are ordinary prunings.
There is one choice for stopping, and at most $T_i$ choices of
next class at remaining depth $i+1$, followed by at most $K_i$
continuations. This is precisely the bound in \eqref{eq:treecount}.
\end{proof}

\begin{proposition}\label{prop:space}
The restricted procedure uses $\ex d(O(n))$ deterministic space for
$d\ge1$ and polynomial space at depth zero.
\end{proposition}
\begin{proof}
We look for a short list certifying all dependencies inside one class.
Put $B_0(T)=\mathrm{false}$. For $k+1$ remaining calls,
$B_{k+1}(T)$ holds if there is a list of at most $K_d$ pruned diagrams
of the class of $T$, including $T$, such that every member is locally
correct and every request of every member has a target either
\begin{enumerate}
\item in this list, or
\item in a strictly larger class, with $B_k(U)$ true of that target $U$.
\end{enumerate}
The test for nonvalidity looks for a root omitting $A$ with $B_{H_d}$
true. To see soundness, the union of the families satisfying some
$B_k$ is closed. Indeed any member of a witnessing list can serve
as its distinguished member, since the strict upper classes are the
same for all members. For completeness take a closed pruned family
as in Lemma~\ref{lem:prune}. At $T$ list a representative of every
isomorphism type in its class in this family, choosing $T$ itself
for its type. Replacing a target by an isomorphic one preserves a
request. Other targets are strictly higher, since a map witnesses
the request. Induction on the remaining chain length proves the claim.

The search enumerates the lists one at a time. Generate pruned
trees recursively from a label and a list of children. Ordinary
children must be pairwise incomparable. A possible distinguished
child can continue the path, and must dominate none of the ordinary
children. This exactly describes the pruned shapes. A set of
inequivalent children at remaining depth $i$ has size at most $T_i$,
so the generator can stop extending such a list at that bound.
The numbers needed in the enumeration at depth $d$ are
$T_0,\ldots,T_{d-1}$, $K_d$ and $H_d$. They are all bounded by
$D=\ex d(n+3)$, by \eqref{eq:historybound}. Thus there is no need
to store the entire universe at depth $d$.

One tree needs at most $(n+2)K_d$ bits with a label and two delimiters
per node. The lists on the recursion stack take at most
$H_d(n+2)K_d^2\le D^4$ bits. Generating the next candidate, storing
the positions of suspended loops, and testing maps and local
conditions also take space polynomial in $D$ with absolute degree.
For instance one may enumerate parenthesised strings up to the tree
bound and check the shape, with one candidate per active loop.
The total is at most $(n+3)^k$ at depth zero and
$\ex d((n+4)(k+1))$ at positive depth, for some absolute $k$.
Here we used $\ex d(x)^k\le\ex d((x+1)(k+1))$ for $d\ge1$.
\end{proof}

\subsection{One indexed search for both bounds}\label{sub:indexed}

We give the implementation used in the formal proof of
Theorem~\ref{th:sizes}. At positive depth a single computation
suffices for both time and space. The important choice is to
bound the \emph{total} size of a forest. Giving each node the same
bound on its branching and then reserving all possible descendants
would introduce a polynomial degree depending on $d$.

Put $D=\ex d(n+3)$ and $b=D^2$. A candidate is now an ordered forest
of depth at most $d$ and at most $b$ nodes in total. Each label is a
list of at most $n$ row addresses. We read it as a set, allowing
repetitions. Write $p\in L$ when $p$ is a root tree of the forest
$L$. For a family $\mathcal A$, write
$\mathsf{Pass}(q,\mathcal A)$ if every occurrence in $q$ is locally
correct and all its requests have witnesses rooted in $\mathcal A$.
Starting with $\mathcal L_0=\varnothing$, put
\begin{equation}\label{eq:alive}
 p\in\mathcal L_{k+1}
 \quad\Longleftrightarrow\quad
 \exists L\ \bigl(p\in L\ \land\
   \forall q\in L\ \mathsf{Pass}(q,L\cup\mathcal L_k)\bigr),
\end{equation}
where $L$ ranges over the candidates.

\begin{lemma}\label{lem:alive}
The query $A$ is nonvalid iff some $p\in\mathcal L_D$ omits $A$
at its root.
\end{lemma}
\begin{proof}
The union of all $\mathcal L_k$ is closed under requests. Indeed,
every member of a witnessing list $L$ belongs to the same
$\mathcal L_{k+1}$, and the external replies lie in $\mathcal L_k$.
The model construction of Lemma~\ref{lem:survive} applies verbatim,
distinguishing occurrences of repeated children. Conversely, every
class list from Proposition~\ref{prop:space} has at most $K_d$
trees of at most $K_d$ nodes each. Thus $K_d^2\le b$ suffices for
its representation. Induction on $k$ gives $B_k(T)\Rightarrow
T\in\mathcal L_j$ for every $j\ge k$, using the very same list.
Now $H_d\le D$. In particular no check for a pruned shape or a
strict increase of classes is required during execution.
\end{proof}

\smallskip\noindent\textit{The program.}
An invocation with budget $k$ and a condition on a root tests whether
a member of $\mathcal L_k$ satisfies that condition. There are just
two such conditions. Initially the root must omit the query. A
recursive invocation must give an image for a specified path in
another tree and satisfy the endpoint condition of the request.
The program stores the path, its remaining depth and the address
of the requesting formula. It can therefore check a proposed image
by testing domination up the two paths and then inspecting the
endpoint. At budget zero an invocation fails.

For positive budget generate $L$ by binary choices. At a forest
with $j+1$ nodes available either stop, or choose a label one
address at a time and split $j$ between the children of the new root
and its later siblings. Try splits $(0,j),(1,j-1),\ldots,(j,0)$
by moving one unit at a time. At remaining depth zero give all
$j$ units to the siblings. Save the pending siblings while building
the children. Unused units may be discarded, so this enumerates
exactly the candidates. Scan the result for a root satisfying the
given condition and check all occurrences and all relevant rows.
For each request try a witness inside $L$ or make a fresh invocation
with one less unit of recursion budget. Both checks refer to the
same generated forest. These operations implement \eqref{eq:alive}
without storing any of the families $\mathcal L_k$.

\smallskip\noindent\textit{A height bound.}
View the instructions as a binary tree. A terminal instruction
returns a bit, a unary instruction continues or negates, and a binary
instruction combines two results by conjunction, disjunction or
equivalence. Let $h$ count instructions on a longest branch.
The following bounds on $h$ explain why the polynomial degree is
absolute. The cost of the continuation is added once in each case.
\begin{enumerate}
\item Generation with $j$ nodes available adds at most
$G(j)=j(n(n+2)+5+j)+1$. A label uses at most $n$ scans of the
$n$ addresses. For a split $i+i'=j$ the two recursive generation
costs add, and $G(i)+G(i')\le G(j)+1$. The difference
$G(j+1)-G(j)$ pays for a label, the split scan and the returns.
\item A path walk through a forest adds at most
$W=(d+1)(b+3)+b+2$. At each depth a branch can skip at most
$b$ siblings. A domination test scans the source children universally
and the target children existentially. Along a branch the two scans
add at most $2b$ advances per level. Inclusion uses a pair of label
scans. Even for a prescribed image, a branch either checks a pair
of subtrees or moves to the next pair of ancestors. A common bound
for these tests and the local tests is
$J=(d+2)(2b+2n+8)+d+3$.
\item A search for an image adds at most $J+1+W$.
Checking all occurrences adds a further walk and a scan of the
$n$ rows. An invocation adds at most
$G(b)+J+2W+n+7$ to the height at the preceding budget.
Crucially a branch enters at most one recursive reply from that
invocation.
\end{enumerate}
The program constructs $D$ by $d$ stages of repeated doubling and
$b$ by nested unit increments. Preparation contributes at most
$D(D+1)+1+d(D(D+2)+2)+2$ instructions to the height.
Including the failing call at budget zero gives
\[
 h\le 1+D\bigl(G(b)+J+2W+n+7\bigr)+D(D+1)+d\bigl(D(D+2)+2\bigr)+3 .
\]
Since $d<n\le D$ and $b=D^2$, this is an absolute polynomial
bound in $D$.

\smallskip\noindent\textit{Deterministic execution.}
Evaluate the instruction tree left to right with a stack. A binary
instruction saves its right operand and the gate. On return it
replaces that frame by the first bit and the gate, then evaluates
the right operand. Induction gives at most $h$ frames and at most
$4\cdot 2^h-3$ transitions to first halt. In the binary case the
two computations of height at most $h-1$ incur three further
transitions.

One must also bound the \emph{contents} of the frames. Count one
unit per constructor and charge a natural number $x$ its value.
The space measure charges eight words per unit, enough for a tag
and all fields of any record. Count every occurrence in the fully
expanded data, even when two fields share a list. At distance $i$
from the initial instruction put
\[
 N=n+3+i,\qquad U=(N+8)^2,\qquad V=N(U+1)+1.
\]
During construction the partial result and the pending construction
frames share a bound $U$. In the label and split phases this includes
the current label and the remaining counters of that construction.
Creating a link and saving an address or counter fits the increment
$(N+9)^2-(N+8)^2=2N+17$.
On return the children are transferred to the pending root and
the root to the pending list. Each transfer uses its stored data
once. During a walk the forest has size at most $U$, and a path
has at most $N$ entries of size at most $U$, hence size at most $V$.
An extension prepends one such entry. The potentially long lists
in a comparison are tails of existing lists. These invariants are
preserved by both successors of every binary instruction.

In particular each command has size at most $10+4N+5U+2V$.
Taking $i=h$ bounds the whole stack and active command by
$8(h+1)(14+4N+5U+2V)$ words. Adding the input table still gives
a polynomial in $D$. This argument counts all configurations,
including those during unsuccessful guesses.

\smallskip\noindent\textit{Absorption and the propositional case.}
Choose an absolute $k$ bounding both $h+2$ and the peak space by
$D^k$. For $d\ge1$ this gives
\[
 \text{space}\le D^k\le\ex d((n+4)(k+1)),\qquad
 \text{time}\le 2^{D^k}\le\ex{d+1}((n+4)(k+1)).
\]
At depth zero we retain the polynomial space bound. To obtain a
linear exponent in the time estimate we use the deletion algorithm
of Section~\ref{sec:upper} at depth zero. Generate all $2^n$ labels
by doubling a list for each address. Use a cursor on the original
list with one extra cell to count $2^n+1$ passes. Each pass scans
the surviving labels and rows. To witness a missing implication
scan the previous list for a superset containing the antecedent and
omitting the consequent. Each subset test uses nested address
scans. The machine retains the previous list until the filtered
list is complete.

For an explicit estimate put $B=2^n$. Doubling a list of $s$
labels takes at most $3s+4$ transitions by two reversals and one
scan adding the new address. Generation thus takes $O(B^2)$
transitions. A subset test costs $O(B^2)$ and searching the
previous list for one witness costs $O(B^3)$. Checking all rows of
one label costs $O(B^4)$, one pass $O(B^5)$ and all passes
$O(B^6)$. The final scan for the root address costs $O(B^2)$.
Charging the initial dispatch gives the asserted uniform time bound.
This completes the upper bounds of Theorem~\ref{th:sizes}.

\subsection{Decision procedures on binary words}\label{sub:binary}
We give two direct tape implementations to establish the class
inclusions independently of the indexed cost convention. Let $w$
be the input and $h=|w|$. At each bit offset try to read a complete
formula prefix. This can be done in polynomial time by maintaining
the number of missing arguments, reading the tags and checking
canonical atom encodings. The first child follows the tag and the
second follows the prefix coding the first child. We keep \emph{all}
successful offsets, even those occurring accidentally within a code.
Their formulas form a subformula-closed stock of size at most $h$.
At every point equal formula strings must have equal label bits.
This handles even very large letter indices by comparing substrings.
A separate check requires a single well-formed formula occupying
the whole input.

\smallskip\noindent\emph{Fixed depth.}
For a fixed $d$ check the input depth and form a unary string of
length $D=\ex d(h+3)$. This uses $d$ rounds of exponentiation,
each producing $2^a$ marks from $a$ by repeated doubling.
We describe a bounded game whose first player certifies
nonvalidity. A move supplies a \emph{bundle} of diagrams. Reserve a
forest of $D$ full $D$-ary trees of height $d$, with $D$ label bits
and one active bit at each node. Only nodes active all the way to
their root are used. Thus a bundle is a word of length
\[
                    (D+1)(D+D^2+\cdots+D^{d+1}).
\]
Require consistency of labels and local correctness at all used
nodes, and an initial root omitting the input. The opponent selects
a level, a node and a formula offset. A choice indicating no request
ends the play successfully. A request may be discharged by a witness
in the current bundle. Otherwise the first player supplies another
bundle containing a witness, and the game continues there. At most
$D$ bundles are allowed on a play, including the first one.

The class lists in the preceding proof give a strategy, since both
$K_d$ and $H_d$ fit within $D$. Conversely, take all diagrams occurring
in bundles from which the first player wins with some remaining
positive budget. Every request in one of these diagrams can be
challenged. Its answer lies in the same family. This gives closure,
so Lemma~\ref{lem:survive} applies. The game verifier need not check
pruning or compare classes. Repetitions and order among siblings
also cause no difficulty, since equality of the sets of children
up to repetition preserves each domination test and every request.

For fixed $d$, both the bundle length and the number of challenges
are polynomial in $D$. The tests for paths, domination, relevance
to the remaining depth and local correctness use scans and bounded
loops nested to depth depending only on $d$. Evaluate the game
deterministically in depth-first order, storing the current word,
challenge, reply counter and remaining budget at each of at most
$D$ levels. The counter enumerating replies needs only the length
of a reply in bits. This is polynomial space in $D$, hence
$d$-$\ES$, including $\PS$ at depth zero.

\smallskip\noindent\emph{Unrestricted depth.}
Use unary padding of length $M=\ex{h+1}(h+3)$, obtained as above
with a variable number of iterations. Enumerate strings of $3M^2$
bits. Interpret them as three Boolean matrices of side $M$,
two for $\le,R$ and one for truth, indexed by input offsets and
worlds. Check the preorder, the two lifts, persistence, consistency
of repeated formulas and every forcing equation at successful
offsets. Require a world refuting the formula at offset zero.
These tests use polynomial time in $M$ and $h$ by nested scans.
Induction on formulas proves soundness. A countermodel with at most
$M$ worlds exists whenever required by \eqref{eq:historybound}.
A surjection from $M$ indices onto its worlds gives a certificate
by pulling back both relations and the valuation. Surjectivity
preserves both lifts and forcing, so repeated worlds are harmless.
To check the height of the time bound, observe that
\[
 M=\ex{h+1}(h+3)\le\ex{h+1}(\tow(h+3))=\tow(2h+4).
\]
Constructing the padding costs polynomial time in $M$. Indeed
each doubling can be performed by scans of the two words, and
the number of doublings is at most $(h+1)M$. The enumeration
with its tests takes at most $2^{q(M)}$ steps for a fixed
polynomial $q$, allowing also for the tape simulation.
Choose $c$ with $2^{q(x)}\le\ex c(x)$ for every $x$.
This gives a time bound $\tow(2h+4+c)$, hence membership in
$\PTower$ and in $\Tower$. Preceding this algorithm by a
polynomial-time translation still gives polynomial height, since
both the time and the output length of the translation are
polynomially bounded. We will use this observation also for the
game and the interpolation tests. For either algorithm the
validity test reverses the search outcome on admissible inputs.
This proves the upper bounds of Theorem~\ref{th:main}.

\section{An alternating square game}\label{sec:game}

Domino games encode alternating computation by local
constraints~\cite{Chlebus}. We use a game in which a challenge
precedes the tile choice at \emph{each} cell. The reduction from
space exploits the precise instant at which a new challenge becomes
available.

Let $m\ge2$ and set
\[
 U_0=\{0,\ldots,m-1\},\qquad U_{i+1}=\{0,1\}^{U_i}.
\]
Identify an element of $U_{i+1}$ with the integer it represents in
binary, with its least significant bit at the least element of $U_i$.
Thus $|U_i|=\ex i(m)$. Fix $d\ge1$ and write $N=|U_d|$.

\begin{definition}\label{def:game}
A game has an $N$ by $N$ board with cells $(x,y)$, column first.
The order of play increases $x$ within a row and then increases $y$,
starting the next row at column zero. At each cell Abelard chooses
$u\in\{0,1\}$ and Eloise answers with a tile $a$ in a finite nonempty
set $T$. The letter in the cell is $(u,a)\in\Gamma=\{0,1\}\times T$.
The input contains $m$ in unary, horizontal and vertical tables
$J_H,J_V\subseteq\Gamma^2$, and corner sets $S_0,S_1\subseteq\Gamma$.
Eloise wins if all ordered neighbouring pairs belong to the appropriate
tables and the first and last letters are in the prescribed corner
sets. All tables are explicit. For the uniform problem $d$ is in unary.
\end{definition}

For specificity, a unary field is terminated by zero, and we pair
words by $\langle x,y\rangle=1^{|x|}0xy$. A list concatenates its
length-prefixed elements. Tile names are binary words. Letters
pair a single bit with a tile name. The five lists for
$T,J_H,J_V,S_0,S_1$ are paired to the right, following the unary
parameters $m,d$. At fixed rank the $d$ field may be omitted.
The decoder rejects incorrect formats and undeclared tiles.
Repeated entries are allowed and have no effect.

\begin{lemma}\label{lem:game}
Deciding whether Eloise wins is $d$-$\ES$-complete for each fixed
$d\ge1$. With the rank in unary the problem is $\PTower$-complete
under polynomial-time reductions and $\Tower$-complete under
elementary reductions.
\end{lemma}
\begin{proof}
A depth-first evaluation stores the board and a stack of choices of
polynomial size in $N$ and the input length. Its running time is
bounded by one further exponential in such a polynomial. Since
$\ex d(m)\le\tow(d+m)$, unary parameters give polynomial height.
In the formalisation the upper bounds follow by the polynomial
translation of Section~\ref{sec:count} to $\IK$ nonvalidity and
the binary algorithms in Section~\ref{sub:binary}. Those algorithms
use no game hardness assumption.

For hardness we realise the midpoint recursion of~\cite{Savitch}
directly on the board. This uses the same alternation of guessing
and checking as the alternating-time simulation of deterministic
space~\cite{CKS}. One row guesses an entire intermediate
configuration. The \emph{first challenge of the next row} selects
which half of the computation to check.

\smallskip\noindent\emph{A local transition.}
Fix a deterministic decider and an input $w$ of length $h$.
Make both halting states stationary, remembering the outcome.
Let $\Sigma$ consist of tape symbols, each optionally marked with a
state. An initial configuration is the input padded with blanks
and the starting state on the first symbol, using a marked blank
when the input is empty. Work on the first $N$ positions. There is
a local relation $F\longrightarrow G$ on words in $\Sigma^N$.
At every column the output symbol is computed from a window of
three consecutive input symbols with an exterior sentinel at either
end. The old head writes its symbol, and the new state mark comes
from a stationary head or a neighbour moving to this column.
Use any fixed priority if multiple marks arrive. Forbid a head move
past a sentinel. From an input with exactly one head these tests
give precisely a legal machine step, again with exactly one head.
Write $\mathrm{Acc}(G)$ when every mark in $G$ is accepting.

Define a relation on arbitrary words by
\begin{align*}
 \mathcal R_0(F,G)&\iff F\longrightarrow G,\\
 \mathcal R_{j+1}(F,G)&\iff
 \exists X\in\Sigma^N\
    \bigl(\mathcal R_j(F,X)\land\mathcal R_j(X,G)\bigr).
\end{align*}
For genuine $F$, induction on $j$ identifies $\mathcal R_j(F,G)$
with $2^j$ legal steps ending in $G$. In the forward implication the
left half of the induction proves that the guessed midpoint is
genuine, allowing the induction to be applied to the right half.

\smallskip\noindent\emph{The tables.}
A row carries three words $F,X,G$, giving its two endpoints and
a proposed midpoint. A tile has a three-column window of triples
from $\Sigma^3$, with possible sentinels in the outer slots.
It also carries a request bit $v$, flags for the first and last
rows, and a cursor in $\{0,\ldots,h'\}$, where $h'=\max(1,h)$.
The tests are as follows.
\begin{enumerate}
\item Horizontally, the windows overlap in two triples, and the
request and flags agree. The cursor starts at zero at a left
sentinel and increments with saturation at $h'$. At a left sentinel
the request $v$ must equal the challenge bit of that cell.
\item The initial corner requires a left sentinel and the first-row
flag. The final corner requires a right sentinel and the last-row
flag. Vertical pairs preserve the presence of either sentinel.
Consequently the two sentinel columns are correct throughout.
The flags are required on the indicated rows. Additional occurrences
only impose extra tests.
\item On a row marked first, $F$ must be the initial configuration
and $\mathrm{Acc}(G)$ must hold. The cursor picks out the input
symbol, with blank at saturation. On a row marked last require
$F\longrightarrow G$ using the projected window of $F$.
\item For consecutive rows $(F,X,G)$ and $(F',X',G')$ use the
\emph{new} request bit $v'$ to check, column by column,
\[
               (F',G')=
               \begin{cases}
                   (F,X)&v'=0,\\
                   (X,G)&v'=1.
               \end{cases}
\]
\end{enumerate}
These are tests of a tile, a corner letter or a pair of neighbouring
letters. The request check at the left sentinel can be placed in the
horizontal table since $N>1$. Tile tests filter the finite alphabet
itself. There are tiles with neither row flag set regardless of
the input. For the fixed machine all data except the cursor have
constant range, hence the five lists can be generated by polynomially
many scans of the input and candidate tiles and pairs.

\smallskip\noindent\emph{Correctness.}
Let $I$ be the initial word on $N$ columns. We claim
\begin{equation}\label{eq:midpoint}
 \text{Eloise wins}\quad\Longleftrightarrow\quad
 \exists G\ \bigl(\mathrm{Acc}(G)\land\mathcal R_{N-1}(I,G)\bigr).
\end{equation}
For the reverse implication, on a row with $j$ further rows available
Eloise has endpoints satisfying $\mathcal R_j$. She chooses a witnessing
midpoint when $j>0$, and any middle word when $j=0$. All windows
can now be written with the given first challenge as the request.
Both possible choices in the next row are justified by the same
midpoint. The final row checks a single transition.

Conversely, fix all challenges away from the first column to zero
and play a winning strategy. A completed row with $j$ more rows to
play satisfies $\mathcal R_j(F,G)$ by induction on $j$. For $j=0$
use the last-row test. In the induction step play each possible
first challenge of the next row after the \emph{same completed row}.
The two induction hypotheses then use exactly the same $X$.
The first-row test yields \eqref{eq:midpoint}. This argument also
explains why choosing the half before the midpoint was committed
would give a different game.

\smallskip\noindent\emph{Dimensions.}
Suppose the largest visited index is at most $s$, and let $a=|\Sigma|$.
Prior to the first halt a configuration cannot repeat. The first
$s+1$ marked symbols determine the configuration since the remaining
input is unchanged. There are at most $a^{s+1}\le 2^{a(s+1)}$
possibilities. Choose
\begin{equation}\label{eq:squarewidth}
                          N>a(s+1).
\end{equation}
Then $2^{N-1}$ steps suffice, and the head never leaves the chosen
columns. The initial word can even be truncated if an unused suffix
lies beyond the board. By stationarity and \eqref{eq:midpoint},
Eloise wins exactly on accepted inputs.

For fixed $d\ge1$, take $s=\ex d(p(h))$ with $p(h)=(h+2)^k$
and $m=p(h)+2a+3$. This suffices since
$\ex d(x+c)\ge 2^c\cdot\ex d(x)$ for $d\ge1$.
For the two uniform assertions use a time bound $\tow(e(h))$
as a bound on the largest visited index. By Section~\ref{sec:prelim}
we may take $e(h)=\ex j((h+2)^k)+1$, with $j=0$ in the
polynomial-height case. Set
\[
           d=e(h),\qquad m=1+2a+3.
\]
Then $N=\ex d(m)$ again satisfies \eqref{eq:squarewidth}.
Only the rank field has to depend on $e$. In particular the
reduction never writes the board itself. It writes $(h+2)^k$
marks, performs $j$ unary exponentiations and appends one mark.
For fixed $j$ this takes elementary time. At $j=0$ it takes
polynomial time, as does writing the remaining fields by the
table construction above. This proves both uniform hardness
assertions with their respective reduction bounds.
\end{proof}

We record two variants of the construction. For polynomial space
$s=p(h)$ the same tables at rank one work with
\begin{equation}\label{eq:narrow}
          m=\lfloor\log_2 p(h)\rfloor+1+2a+3.
\end{equation}
Indeed this gives \eqref{eq:squarewidth} and keeps $N=2^m$
polynomial in $h$. This will permit full expansion of position
choices at modal depth zero.

There is also a direct simulation of an alternating machine running
for $N-1$ steps within $N$ columns. Use one configuration per row,
with a row-wide request and an outgoing action bit. In a vertical
pair require the lower centre to be the update of the upper window
for that action. At a marked centre require the action to be legal
and, in a universal state, equal to the request. The initial and
final rows check the input and acceptance, respectively. A machine
strategy determines each row after seeing its first challenge.
Conversely fix irrelevant challenges to zero and read the row action
from its first tile. At universal configurations the first challenge
selects either action, and at existential configurations the response
to challenge zero determines a legal choice. The update test
propagates the unique head. Induction on the remaining rows proves
the equivalence.

\subsection{What the modal reduction must do}

For the game $B$ of Definition~\ref{def:game} we construct $\Phi_B$ of
depth $d$ such that
\begin{equation}\label{eq:goal}
  \IK\not\models\Phi_B\quad\Longleftrightarrow\quad
  \text{Eloise wins on the $N$ by $N$ board}.
\end{equation}
The construction works for $m\ge1$. There are two uses of a play.
In the board game a letter records a challenge and a tile. In a
second game it records a bit and the incoming carry for addition
of one. The second game supplies both a position and its successor
to the first game. Its own positions can be supplied in just the
same way, one modal level further down.

\section{Plays and the first modal level}\label{sec:syntax}

\subsection{The propositional rules of play}\label{sub:move}
Consider a nonempty finite linearly ordered list of positions. For
each position $i$ and letter $\lambda=(u,t)$ let $C_i(\lambda)$ be
an IPL formula, the \emph{commitment} to $\lambda$ at $i$. We specify
its internal form later. Put
\[
 R_i^u=\bigvee_{t\in T} C_i(u,t),\qquad F_i=R_i^0\lor R_i^1.
\]
Use four flags $s,A,e,D$ for the start test, an active play, a spent
play and a completed play. At a point omitting $s$ we require the
following formulas. A play is called unspent where $e$ is not forced.
Writing $i_0$ for the first position and $j$ for the position after
$i$ when it exists, put
\begin{align}
 \mathsf{Begin}(i_0)&=(A\to(e\lor F_{i_0}))\to s,\label{eq:pregame}\\
 \mathsf{Excl}(i)&=\bigwedge_{a,b\in T}
  ((A\land C_i(0,a)\land C_i(1,b))\to e),\label{eq:playexcl}\\
 G_i^u&=
 \begin{cases}
 R_i^u\to(e\lor F_j)&\text{if $j$ exists},\\
 (R_i^u\land D)\to e&\text{otherwise},
 \end{cases}\nonumber\\
 \step(i)&=\bigwedge_{u=0,1}\bigl(A\to(G_i^u\to(e\lor F_i))\bigr).
 \label{eq:playstep}
\end{align}
For every forbidden pair $\lambda,\mu$ at positions $i,k$ require
\begin{equation}\label{eq:playban}
 \mathsf{Ban}(i,k;\lambda,\mu)=
 (D\land C_i(\lambda)\land C_k(\mu))\to e .
\end{equation}
A forbidden single letter uses $i=k$ and $\lambda=\mu$.
Write $\mathcal D$ for the conjunction of these \emph{duties},
including \eqref{eq:playexcl} and \eqref{eq:playstep} at every position.
Its expansion may already exceed the intended size of the reduction.

\begin{lemma}[Online play]\label{lem:play}
Suppose $w\V\mathcal D$ and $w\nv s$. Eloise has a winning strategy
for the game with the given prohibitions. For a list of length $L$
there are $2^L$ pairwise incomparable points above $w$ forcing $A,D$
and omitting $e$, one recording each possible sequence of challenges.
\end{lemma}
\begin{proof}
By \eqref{eq:pregame} the implication $A\to(e\lor F_{i_0})$ fails.
Pass to a future forcing $A$ and omitting both $e$ and $F_{i_0}$.
Suppose inductively that the same holds with $i$ in place of $i_0$.
For either challenge $u$, \eqref{eq:playstep} makes $G_i^u$ fail
there. A witnessing future forces $R_i^u$, hence a particular
$C_i(u,t)$, and still omits $e$. It omits $F_j$ when there is a next
position, and forces $D$ at the last move. Choose such a witness and
tile before going on to the next challenge. All earlier commitments
persist. The completed play satisfies every prohibition by
\eqref{eq:playban}. Two completions differing at a challenge cannot be
comparable, since at the larger point \eqref{eq:playexcl} would force $e$.
\end{proof}

\begin{lemma}[Realising the duties]\label{lem:prefix}
Take all prefixes $p$ from which Eloise can still win, ordered by
extension, including the empty prefix if she wins the game. Suppose
she wins and that a rooted IPL model with root $o$ has the following
properties.
\begin{enumerate}
\item Only $o$ omits $s$. There is an order-preserving map
$p\mapsto x_p\ge o$ whose values force $A$ and omit $e$. Its image
is the set of all unspent points forcing $A$ or $D$.
\item At $x_p$, $D$ holds exactly for a complete prefix, and
$C_i(\lambda)$ holds exactly for a recorded entry $(i,\lambda)$ of $p$.
\end{enumerate}
Then $o\V\mathcal D$.
\end{lemma}
\begin{proof}
The empty prefix witnesses the failure required by \eqref{eq:pregame}.
Exclusion and the bans follow from the record condition and legality
of complete prefixes. To verify a step it suffices to refute $G_i^u$
at every active unspent point where $F_i$ fails. The prefix there
has not yet reached $i$. Extend it by any intervening challenges with
winning answers and at $i$ use challenge $u$ with a winning answer.
Stop immediately after this move. The resulting representative
witnesses failure of $G_i^u$, also when $i$ is last.
\end{proof}

\subsection{Selecting an explicit word}\label{sub:selectors}

An IPL template $H$ has ordinary letters and pairs of parameter
letters $b_i^0,b_i^1$ for $0\le i<n$. For $w\in\{0,1\}^n$,
$H[w]$ replaces $b_i^v$ by $\top$ if $w_i=v$ and by $\bot$
otherwise. To impose every instance use an ordinary letter $s$ and
fresh letters $L_i,E_i$ for $0\le i\le n$. Write
\[
 \mathsf{Copy}(p,q)=(p\to\bx q)\land(\di q\to p).
\]
This is Lemma~\ref{lem:copy} with the guard $\top$. Define
\begin{align*}
 J_i^v&= L_i\to\bigl(((L_{i+1}\land b_i^v)\to E_{i+1})\to E_i\bigr),\\
 H_*&= L_0\land\bigwedge_{i<n}
  \bigl(J_i^0\land J_i^1\land((b_i^0\land b_i^1)\to\bot)\bigr)
   \land (L_n\to(E_n\lor H)),\\
 \mathsf{Sel}_s(H)&=
 \bigwedge_{p\ \mathrm{ordinary\ in}\ H}\mathsf{Copy}(p,p)
 \ \land\ (\bx E_0\to s)\ \land\ (s\to\bx E_n)\ \land\ \bx H_* .
\end{align*}

\begin{lemma}[Selection and collection]\label{lem:collect}
If $x\V\mathsf{Sel}_s(H)$ and $x\nv s$, some $x'\ge x$ still omits
$s$ and forces every $H[w]$. Conversely, if a rooted IPL model
forces all instances at its root, one can add a modal layer satisfying
$\mathsf{Sel}_s(H)$ at that root, preserving its original cone and
valuation.
\end{lemma}
\begin{proof}
For a prescribed $w$, failure of $\bx E_0$ supplies $x_0\ge x$ and
$x_0Ry_0$ with $y_0\nv E_0$. Here $H_*$ holds. From a point forcing
$L_i$ and omitting $E_i$, use $J_i^{w_i}$ to reach a future forcing
$L_{i+1},b_i^{w_i}$ and omitting $E_{i+1}$. At $y_n$ we have $H$
and the parameters are fixed throughout its cone by exclusion.
Lift $y_0\le y_n$ back along the edge by \eqref{B} to $x_1\ge x_0$.
Since $s\to\bx E_n$ holds, $x_1\nv s$. Copying, with the parameters
now constant, gives $x_1\V H[w]$. Repeat in this new cone for the
remaining words. Each earlier instance persists.

For the converse take a disjoint layer of pairs $(x,p)$, where $x$
is a source point and $p$ a binary prefix of length at most $n$.
Use the product order and all edges $xR(x,p)$. A source extension
can keep $p$ fixed and a target extension projects to the source,
giving both lifts. Pull ordinary letters back from $x$, interpret
$b_i^v$ by $i<|p|$ and $p_i=v$, and put
\[
 L_i\ \Longleftrightarrow\ i\le |p|,\qquad
 E_i\ \Longleftrightarrow\ i<|p|\text{ or }x\V s .
\]
When $L_i$ holds and $E_i$ fails the prefix has length $i$ and
either bit can be appended without changing $x$. This proves both
$J_i^v$. At length $n$ the hypothesis gives the instance of $H$.
The empty prefix witnesses failure of $\bx E_0$ wherever $s$ fails.
All remaining clauses follow from the definitions.
\end{proof}

\subsection{The square at depth one}\label{sub:depthone}

Pack a cell $(x,y)$ as $i=x+2^m y$, with the column in the low bits.
For a sample letter $I$, bit letters $B_k^v$ and value letters
$V_\lambda$, set
\[
 C_i(\lambda)=
  \left(I\land\bigwedge_{k<2m}B_k^{i_k}\right)\to V_\lambda .
\]
The following template $H_B$ has $4m$ parameters, each represented
by its two literals. The two halves specify packed positions $i,j$.
In place of the long conjunction for $i$ print
\[
 \bigwedge_{k<2m}\bigl((b_k^0\land B_k^0)\lor(b_k^1\land B_k^1)\bigr)
\]
and similarly for $j$ using the second half. Include the following
duties, each under the indicated propositional guard on the parameters.
\begin{itemize}
\item Require $\mathsf{Begin}(i)$ for $i=0$ and $\mathsf{Excl}(i)$
unconditionally.
\item Require $\step(i)$ with next position $j$ when $j=i+1$ without
overflow, and its final version when $i$ is maximal.
\item Use \eqref{eq:playban} on $i,j$ for illegal horizontal or vertical
letters when the respective coordinate tests identify these neighbours.
Enforce the two corner conditions on $i$ with the other position arbitrary.
\end{itemize}
For the last condition one may forbid every pair whose first letter
is illegal at the chosen corner. Taking $j=i$ gives the single-letter
ban. Equality and endpoint tests are conjunctions of local bit tests.
For increment, the low-to-high sequence of old and new bit pairs must
belong to
\[
              (10)^*\,01\,(00\mid11)^* .
\]
The first pair is $10$ or $01$. After $10$ the same alternatives
are allowed, after any other pair the two bits must be equal, and the
last pair cannot be $10$. These conditions give a linear formula by
listing the permitted pairs of adjacent symbols. Use the full
$2m$ bits for the order of play, and the two separate $m$-bit
windows for the neighbour tests. For fixed parameters the guards
are constant on the cone. Thus all $H_B[w]$ together give precisely
the required duties.

Take $\Phi_B=\mathsf{Sel}_s(H_B)\to s$. Lemmas~\ref{lem:collect}
and~\ref{lem:play} extract a winning strategy from any refutation.
Conversely, below the winning prefixes place an idle root. At prefixes
set $s,A$ true and $e$ false, and set $D$ exactly at completion.
Above each prefix attach terminal, spent samples $(i,\lambda)$ with
$I$, the bits of $i$ and exactly $V_\lambda$. A sample must respect
the entry at $i$ if present and can have any letter otherwise.
Keep all inherited flags at the samples. A recorded entry is thereby
committed, whereas for an unrecorded position one may sample the
opposite challenge. Lemma~\ref{lem:prefix} applies. The converse of
Lemma~\ref{lem:collect} now refutes $\Phi_B$.

\section{Selecting an address by playing its bits}\label{sec:extract}

For the higher ranks a single selection must range over words too
long to have a separate letter for each bit. We first give a
construction with one coordinate. Section~\ref{sec:construction}
uses two copies at the same modal level.

\subsection{Address formulas and totality}\label{sub:samples}
Write $n_r=|U_r|$ and number our ranks starting at $1$. Thus an
address in $U_r$ has $n_{r-1}$ bits. Introduce public sample letters
$I_r,Z_r$ and bit values $P_r^0,P_r^1$, together with $B_k^0,B_k^1$
for $k<m$. Abbreviate
\[
 [r:E]F=(I_r\land E)\to(Z_r\lor F),\qquad [r]F=[r:\top]F .
\]
A point is \emph{live at rank $r$} if it forces $I_r$ and omits $Z_r$.
Thus $[r:E]F$ requires $F$ at each live future forcing $E$.
Define the external address formulas by
\begin{equation}\label{eq:addrnew}
 X_1(i)=\bigwedge_{k<m} B_k^{i_k},\qquad
 X_{r+1}(w)=\bigwedge_{i<n_r}[r:X_r(i)]P_r^{w_i}.
\end{equation}
The subscript on an integer denotes a bit, starting with bit zero.
These potentially very long IPL formulas specify the meaning of
short tests. The reduction never prints the conjunction over $U_r$.

A cone is \emph{total through $r$} if, for every $1\le j\le r$,
each live rank-$j$ point in it forces some $X_j(i)$ with $i<n_j$.
At rank one this is expressed by
\[
 \mathsf{Seal}=[1]\bigwedge_{k<m}(B_k^0\lor B_k^1).
\]
To pass from rank $r$ to $r+1$ it suffices to have, for every
$i<n_r$,
\begin{equation}\label{eq:unifnew}
 [r+1]\bigl([r:X_r(i)]P_r^0\lor [r:X_r(i)]P_r^1\bigr).
\end{equation}
Indeed, at a live rank-$(r+1)$ point choose one disjunct for each
$i$. The resulting word witnesses totality by \eqref{eq:addrnew}.
Conversely, totality through $r+1$ implies all these formulas.
No uniqueness assumption is made in this argument.

\subsection{An online carry}\label{sub:qualification}
Play on $U_r$ in increasing order. The challenge at $i$ is a bit $u_i$
and the answer is a bit $c_i$. The only prohibitions enforce
\begin{equation}\label{eq:onlinecarry}
 c_0=1,\qquad c_{i+1}=u_i c_i\quad(i+1<n_r).
\end{equation}
This is a winning online strategy, since the incoming carry depends
only on earlier bits. If $w$ has digits $u_i$ then the digits
$u_i\mathbin{\oplus} c_i$ give the low $n_r$ bits of $w+1$.
Indeed $c_i=1$ just when all earlier bits are one. Thus the outgoing
carry at the last digit detects exactly $w=n_{r+1}-1$.

\begin{example}
For $m=2$, $n_1=4$. A play on $U_1$ can select $7\in U_2$.
The columns below are in order of play.
\[
\begin{array}{l@{\qquad}cccc}
 \toprule
 i&0&1&2&3\\ \midrule
 u_i\quad\text{(challenge)}&1&1&1&0\\
 c_i\quad\text{(answer)}&1&1&1&1\\
 u_i\mathbin{\oplus}c_i&0&0&0&1\\
 u_ic_i&1&1&1&0\\ \bottomrule
\end{array}
\]
The same completed play supplies $7$ and $8$. For $15$ the successor
digits would all be zero and the final outgoing carry would be one.
The latter case is needed at the end of a row.
\end{example}

The commitment of the carry play to $p=(u,c)$ at $i$ is
$[r:X_r(i)]V_p$, with four private value letters $V_p$.
Its other private letters are the four play flags. Let $\mathcal L_r$
be the duties of this play, together with \eqref{eq:unifnew}.
For the initial carry forbid at the first position every letter with
second component zero. For propagation forbid each consecutive pair
$(p,q)$ with $q_2\ne p_1p_2$, writing $p=(p_1,p_2)$.
By Lemma~\ref{lem:play}, from $\mathcal L_r$ and failure of the
start flag we can reach an unspent completion with any prescribed
word $w$ of challenges. All its recorded letters satisfy
\eqref{eq:onlinecarry}.

\subsection{Reading a completed play}
For a Boolean function $f$ on letters write
\[
 T_f^b=\bigvee_{p:f(p)=b}V_p,\quad
 f_0(u,c)=u,\quad f_1(u,c)=u\mathbin{\oplus}c,\quad f_2(u,c)=uc .
\]
Require at unspent completions the further condition
\[
 U_r^*=[r]\bigwedge_{p\ne q}\bigl((V_p\land V_q)\to Z_r\bigr).
\]
This excludes two values at one live sample. It has a different
purpose from \eqref{eq:playexcl}, which separates challenges along
the branches of the play. For any pair $P=(P^0,P^1)$ define
\begin{equation}\label{eq:shortmatch}
 M_r(f,P)=[r]\bigl((P^0\land T_f^0)\lor(P^1\land T_f^1)\bigr).
\end{equation}

\begin{lemma}[Reading and substitution]\label{lem:address}
Suppose the cone at $v$ is total through $r$, and $v$ forces $U_r^*$
and all commitments of a completed carry play with letters $p_i$.
Then throughout this cone
\begin{equation}\label{eq:readtrack}
 M_r(f,P)\quad\text{agrees with}\quad
          \bigwedge_{i<n_r}[r:X_r(i)]P^{f(p_i)} .
\end{equation}
In particular $M_r(f_0,P_r)$ and $M_r(f_1,P_r)$ can replace the
addresses of $w$ and $(w+1)\bmod n_{r+1}$ in any IPL formula.
\end{lemma}
\begin{proof}
At a live future forcing $X_r(i)$ the commitment gives $V_{p_i}$,
and $U_r^*$ excludes every other $V_p$. Thus $T_f^b$ holds there
exactly for $b=f(p_i)$. This gives the forward direction. For the
reverse, take any live future and use totality to find an $i$ there.
The argument applies above every extension of $v$, so induction
through implication as well as conjunction and disjunction justifies
substitution. In particular no uniqueness of the public address was
needed.
\end{proof}

We use four guards on $w$. Put $L_1^*=\bigwedge_{k<m}B_k^1$ and
$L_r^*=[r-1]P_{r-1}^1$ for $r>1$. Under totality, $L_r^*$ agrees
with $X_r(n_r-1)$ by \eqref{eq:addrnew}. For $r>1$ the direction
from the address to $L_r^*$ uses the existence of an address at each
live lower sample. The guards are as follows.
\begin{center}
\begin{tabular}{lll}
\toprule
Tag $t$ & Required condition $t(w)$ & Test $Q_r^t$\\
\midrule
$\ast$ & always & $\top$\\
$0$ & $w=0$ & $[r]T_{f_0}^0$\\
$\ell$ & $w=n_{r+1}-1$ & $[r]T_{f_0}^1$\\
$+$ & $w+1<n_{r+1}$ & $[r:L_r^*]T_{f_2}^0$\\
\bottomrule
\end{tabular}
\end{center}
At $v$ as in Lemma~\ref{lem:address}, each true condition implies
its test. For $+$ use the outgoing carry at the last bit.
If every address $i<n_r$ occurs at a live rank-$r$ future of $v$,
the converses hold too, by testing each bit or just the last bit.
Call this additional property \emph{density at $v$}. Extraction only
uses the forward implications. The construction of a countermodel
will ensure density where the reverse implications are needed.

\subsection{A recursive formula for a list of tests}

A rank-$r$ test is a pair $(t,H)$ consisting of a tag and an IPL
template with two places for addresses. Its required instances are
$H(X_r(i),X_r(i+1))$ for $i\in U_r$ satisfying $t(i)$, with the
size of the range in the guard table changed to $n_r$. Only $+$
uses the second place. For the other tags fill both places with
$X_r(i)$. Denote the conjunction of all instances of a list $J$ by
$\mathcal E_r(J)$. In particular $\mathcal L_r=\mathcal E_r(J_r)$
for a constant-size list $J_r$. Use $0$ for the beginning and the
initial carry, $\ast$ for exclusion and \eqref{eq:unifnew}, $+$ for
nonfinal steps and propagation, and $\ell$ for the final step.
In these templates each occurrence of $X_r(i)$ or $X_r(i+1)$
occupies one place.

We construct $K_r(J;s)$ of depth $r$. Here $s$ is a private letter
and may itself occur in $J$. At each new level the auxiliary letters
are chosen disjointly from the copied private alphabet.
At rank one conjoin
$\mathsf{Seal}$ with $\mathsf{Sel}_s(H)$ for a $2m$-bit word
selecting $i,j\in U_1$. The template $H$ is the conjunction of the
tests in $J$ under their bit guards. Use the comparison formula
of Section~\ref{sub:depthone} with $m$ bits for each address place.
For $+$ require $j=i+1$ without overflow. For other tags test $i$
alone and use it in both places. The conjunction of $H[w]$ over
all words is therefore equivalent to $\mathcal E_1(J)$.

For the next rank use one new carry play on $U_r$ with flags
$s_c,A_c,e_c,D_c$. Let $\rho$ fix the public letters and rename
the other source letters to distinct copies disjoint from the new
private letters. Write $\mathsf{Sync}_\rho$ for the conjunction of
$\mathsf{Copy}(p,\rho p)$ on the public letters through rank $r+1$
and the ordinary letters occurring in $J$. The public list includes
all $B_k^b$, the $I_j,Z_j$ through $r+1$ and $P_j^b$ through $r$.
For $(t,H)\in J$ write $\widehat H$ for the result of renaming the
ordinary letters by $\rho$ and filling the places with
$M_r(f_0,P_r),M_r(f_1,P_r)$, using the first twice when $t\ne+$.
Define
\begin{align}
 \mathsf{Check}_r(J)
 &= (D_c\to(e_c\lor U_r^*))\land
 \bigwedge_{(t,H)\in J}
 ((D_c\land Q_r^t)\to(e_c\lor\widehat H)),\nonumber\\
 K_{r+1}(J;s)
 &=\mathsf{Sync}_\rho\land(\bx s_c\to s)\land(s\to\bx e_c)
 \land\bx\bigl(K_r(J_r;s_c)\land\mathsf{Check}_r(J)\bigr).
 \label{eq:recselect}
\end{align}
In particular there is one occurrence of the recursive formula,
whatever the number of tests.

\begin{proposition}[Simultaneous selection]\label{prop:simultaneous}
If $x\V K_r(J;s)$ and $x\nv s$, some $x'\ge x$ still omits $s$,
has a cone total through $r$ and forces $\mathcal E_r(J)$.
\end{proposition}
\begin{proof}
Rank one follows from Lemma~\ref{lem:collect} and $\mathsf{Seal}$.
For the step, prescribe $w\in U_{r+1}$. Failure of $\bx s_c$
gives $a\ge x$ and $aRy$ with $y\nv s_c$. The induction hypothesis
at $y$ supplies a future forcing $\mathcal L_r$ and omitting $s_c$,
with totality through $r$. Clause~\eqref{eq:unifnew} extends totality
through $r+1$. Play the bits of $w$ as challenges from this future
and take the unspent completion $v$. The boxed check gives $U_r^*$
and all the required $\widehat H$ at $v$, since the true guards pass.
By Lemma~\ref{lem:address} these are the renamed external instances.

Use \eqref{B} on $aRy$ and $y\le v$ to obtain $a'\ge a$ with $a'Rv$.
The clause $s\to\bx e_c$ ensures $a'\nv s$. By copying, $a'$ forces
the instances for $w$. It also inherits totality. Indeed a live sample
above $a'$ lifts by \eqref{F} to a live sample above $v$, and the
address found there transfers back by Lemma~\ref{lem:copy}.
Repeat for all $w$, using persistence of the formula, the earlier
instances and totality. The number of repetitions enters the semantic
argument only.
\end{proof}

\section{Products of histories and the two coordinates}\label{sec:construction}

\subsection{Realising one selection}\label{sub:join}
Call an IPL model rooted at $o$ \emph{regular through $r$ for $s$}
if $s$ holds exactly away from $o$, the model is total through $r$,
and at each positive rank $j\le r$ every live point has a unique
address and every address occurs at a live point above $o$.
Density is required at the root.

\begin{lemma}[Adding a play]\label{lem:join}
Suppose $X$ is regular through $r+1$ for $s$. There is an IPL model
$Y$ regular through $r+1$ for $s_c$, with a bounded projection onto $X$
preserving the copied letters, whose root forces $\mathcal L_r$.
If $X,o\V\mathcal E_{r+1}(J)$ then the root of $Y$ also forces
$\mathsf{Check}_r(J)$.
\end{lemma}
\begin{proof}
Let $\mathcal H_r$ consist of the winning prefixes of the carry game
on $U_r$, with a new least element $\blank$ below the empty prefix.
Take $Y=X\times\mathcal H_r$ with the product order. Pull each
$\rho p$ back from $p$ along the first projection. This projection
is bounded, since one can keep the history fixed. It preserves and
reflects all public address formulas. Regularity of these data follows,
using $(x,\blank)$ for witnesses of density. Interpret the new flags
at $(x,p)$ by
\begin{align*}
 A_c&\iff p\ne\blank, & e_c&\iff x\ne o,\\
 s_c&\iff x\ne o\text{ or }p\ne\blank, &
 D_c&\iff p\text{ is complete}.
\end{align*}
Put $V_\lambda$ there if for some $i<n_r$, $x\V X_r(i)$ and
$(i,\lambda)$ is recorded in $p$. All these valuations are hereditary.
The unspent active representatives are precisely $(o,p)$ with
$p\ne\blank$. At each such representative
\begin{equation}\label{eq:record}
 (o,p)\V [r:X_r(i)]V_\lambda\quad\Longleftrightarrow\quad
                                  (i,\lambda)\in p .
\end{equation}
For the reverse implication the entry persists. For the forward
implication take a live point of address $i$ above $o$ and keep
$p$ fixed. Uniqueness there forces the index witnessing $V_\lambda$
to be $i$. Lemma~\ref{lem:prefix} now gives the carry duties, and
inherited totality gives \eqref{eq:unifnew}.

An unspent completion is $(o,p)$ for a full history $p$.
At its live futures uniqueness of the public address and consistency
of the history give $U_r^*$. Each address is still available by
holding $p$ fixed. The converse guard implications therefore apply.
The projected instances from $\mathcal E_{r+1}(J)$ give the required
short formulas by Lemma~\ref{lem:address}. This verifies the check
at all relevant completions.
\end{proof}

\begin{proposition}[Realisation]\label{prop:realiseone}
If a rooted IPL model $X$ is regular through $r$ for $s$ and its
root forces $\mathcal E_r(J)$, one can extend it to an $\IK$ model
forcing $K_r(J;s)$ at that root. The original points retain their
valuations and their entire intuitionistic cones.
\end{proposition}
\begin{proof}
At rank one use Lemma~\ref{lem:collect}. For the step apply
Lemma~\ref{lem:join} and then the induction hypothesis to the product
and $J_r$. Use the disjoint union of $X$ and the resulting model
with no cross-component intuitionistic comparisons. Retain all edges
of the latter model and add exactly the edges
\[
                       x R (x,p)\qquad(p\in\mathcal H_r).
\]
Here the target denotes the original product point in the recursive
model. Both lifts follow from the product projection, since a future
of a product point is still in the product. The copied letters agree.
At the source root, $(o,\blank)$ witnesses failure of $\bx s_c$.
At every other source point $s$ holds and all targets above it
force $e_c$. The final box of \eqref{eq:recselect} holds by persistence
from the product root. That root retained the propositional check,
and no outgoing edge of the recursive model changed.
\end{proof}

\subsection{Two selections in a single layer}\label{sub:twin}
Now take $d=r+1\ge2$ and $N=n_{r+1}$. A cell has coordinates
$x,y<N$. To describe them use two public pairs of bit values
$P_r,P_{r+1}$ on the \emph{same} rank-$r$ samples. Write
\[
 X(w)=\bigwedge_{i<n_r}[r:X_r(i)]P_r^{w_i},\qquad
 Y(w)=\bigwedge_{i<n_r}[r:X_r(i)]P_{r+1}^{w_i}.
\]
Thus $X(w)=X_{r+1}(w)$. The board commitment to $\lambda$ at $(x,y)$ is
\begin{equation}\label{eq:boardcommit}
        [r+1:X(x)\land Y(y)]V_\lambda .
\end{equation}
Use private flags $s,A,e,D$ for the board and write $w^+=(w+1)\bmod N$.
We need tests with two guards, one on each coordinate. Their templates
may use any of the four places $X(x),X(x^+),Y(y),Y(y^+)$.
Table~\ref{tab:board} specifies the list $J_B$.
Write $h=(x,y)$, $h_x=(x^+,y)$, $h_y=(x,y^+)$ and
$h_{xy}=(x^+,y^+)$. In the table a single-letter prohibition uses
\eqref{eq:playban} with both references to the same entry.

\begin{table}[htbp]
\caption{Board duties. Each row applies under both indicated guards.}
\label{tab:board}
\centering
\begin{tabular}{ccl}
\toprule
$x$ & $y$ & Duty\\
\midrule
$0$ & $0$ & $\mathsf{Begin}(h)$ and prohibit $\lambda\notin S_0$ at $h$\\
$\ast$ & $\ast$ & $\mathsf{Excl}(h)$\\
$+$ & $\ast$ & $\step(h)$ with next $h_x$\\
$\ell$ & $+$ & $\step(h)$ with next $h_{xy}$\\
$\ell$ & $\ell$ & final $\step(h)$ and prohibit $\lambda\notin S_1$ at $h$\\
$+$ & $\ast$ & $\mathsf{Ban}(h,h_x;\lambda,\mu)$ for $(\lambda,\mu)\notin J_H$\\
$\ast$ & $+$ & $\mathsf{Ban}(h,h_y;\lambda,\mu)$ for $(\lambda,\mu)\notin J_V$\\
\bottomrule
\end{tabular}
\end{table}

The wrap to column zero in the fourth row is essential. There is no
horizontal adjacency requirement across that boundary.

Let $J_r^X,J_r^Y$ be two copies of $J_r$ sharing public letters
and using disjoint private flags and value letters, with superscripts
$X,Y$. Within the target of a single edge we first generate $x$, then
$y$. A short board template $\widehat H$ uses the corresponding
$M_r(f_0,P_r),M_r(f_1,P_r)$ for the two column places, computed with
the $X$ play, and $M_r(f_0,P_{r+1}),M_r(f_1,P_{r+1})$ for the row
places, computed with the $Y$ play. Copy the ordinary board letters
as before. Let $\mathsf{Issue}$ conjoin
\begin{align}
 &s^Y\to e^X,\qquad
 D^X\to(e^X\lor U_r^{*,X}),\qquad
 D^Y\to(e^Y\lor U_r^{*,Y}),\label{eq:handoff}\\
 &(D^X\land D^Y\land Q_r^{t,X}\land Q_r^{u,Y})
                  \to(e^Y\lor\widehat H)
 \qquad ((t,u,H)\in J_B).\label{eq:issue}
\end{align}
With $\rho$ now reserving two private alphabets and synchronising
also the additional public pair $P_{r+1}$, set
\begin{align}
 B_*={}&\mathsf{Sync}_\rho\land(\bx s^X\to s)\land(s\to\bx e^Y)
 \land\bx\bigl(K_r(J_r^X\cup J_r^Y;s^X)\land\mathsf{Issue}\bigr),
 \nonumber\\[-2pt]
 \Phi_B={}& B_*\to s .\label{eq:boardformula}
\end{align}
The final test in \eqref{eq:issue} uses only $e^Y$ as an escape.
Indeed the first play may be spent by the time the second finishes.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\node[point,label=above:{$a$}] (a) at (0,1.52) {};
\node[point,label=above:{$a'$}] (b) at (10.3,1.52) {};
\draw[ord] (a)--node[midway,above] {board future} (b);
\node[point,label=below:{$v$}] (v) at (0,0) {};
\node[point,label=below:{$v_X$}] (w) at (5.15,0) {};
\node[point,label=below:{$v_{XY}$}] (z) at (10.3,0) {};
\draw[rel] (a)--node[left] {$R$} (v);
\draw[rel] (b)--node[right] {$R$} (z);
\draw[ord] (v)--node[above] {prepare and play $x$} (w);
\draw[ord] (w)--node[above] {play $y$} (z);
\node[below] at (0,-.44) {$\nv s^X$};
\node[below] at (5.15,-.44) {$\V D^X,\ \nv e^X,\ \nv s^Y$};
\node[below] at (10.3,-.44) {$\V D^X,D^Y,\ \nv e^Y$};
\end{tikzpicture}
\caption{A single application of \eqref{B} returns both coordinates.
The commitments at $v_X$ persist along the second play.}
\label{fig:twin}
\end{figure}

\begin{corollary}[Extraction]\label{cor:extract}
Any refutation of $\Phi_B$ gives a winning strategy for Eloise and
an antichain of $2^{N^2}$ points above the refuting point.
\end{corollary}
\begin{proof}
Depth one was proved in Section~\ref{sub:depthone}. Otherwise pass
to a future forcing $B_*$ and omitting $s$. Fix a cell $(x,y)$.
Failure of $\bx s^X$ supplies the left edge of Figure~\ref{fig:twin}.
Proposition~\ref{prop:simultaneous} at its target prepares both
lists of duties while keeping $s^X$ false. Play $x$ to an unspent
completion $v_X$. The first implication of \eqref{eq:handoff} keeps
$s^Y$ false there. The first play's commitments and uniqueness
condition are now persistent. Play $y$ to an unspent completion
$v_{XY}$. Both sets of short tests read the correct digits, including
the low digits in the wrap case. Hence \eqref{eq:issue} and
Lemma~\ref{lem:address} give the renamed board instances for $(x,y)$.
Lift back by \eqref{B}. The new source still omits $s$ because the
last target omits $e^Y$. Copying returns the instances, and repetition
over all cells collects them at one future. The rows of
Table~\ref{tab:board} give exactly the duties in row-major order.
Apply Lemma~\ref{lem:play} with $L=N^2$.
\end{proof}

\subsection{The address model for a winning strategy}
It remains to justify the simultaneous tests in the converse direction.
We give a concrete model in which the public addresses have the required
density and uniqueness at every lower rank.

Take a product of optional coordinates $z_j\in U_j\cup\{\blank\}$
for $1\le j\le r+1$, with an additional optional coordinate
$z'\in U_{r+1}\cup\{\blank\}$. Order by filling blanks without
changing any written value. At the all-blank root $o$ no coordinate
is written. Interpret the public letters by the following hereditary
conditions, requiring all coordinates used in a bit test to be written.
\begin{align*}
 I_j&\iff z_j\ne\blank, &
 Z_j&\iff z_k\ne\blank\text{ for some }k<j,\\
 B_k^b&\iff (z_1)_k=b, &
 P_j^b&\iff (z_{j+1})_{z_j}=b\quad(1\le j\le r),\\
 &&P_{r+1}^b&\iff (z')_{z_r}=b .
\end{align*}
At a live rank-$j$ point, $X_j(i)$ holds exactly for $i=z_j$.
For $j=1$ the bits give this directly. For $j>1$ all lower
coordinates are blank, so each desired value of $z_{j-1}$ can be
written and tested at a live future. This forces equality at every
bit. Conversely the written value passes each test by induction.
The same reasoning for $Y(y)$ at a live rank-$(r+1)$ point gives
$z'=y$. In particular, if $z'$ is blank one can write $z_r=0$
while leaving $z'$ blank, defeating the first required bit test.
Thus every cell has a live sample, and no live sample codes two cells.

Take the product with the winning board prefixes, again adding an
idle element below the empty prefix. Set $e$ when the address point
is different from $o$, $A$ when the history is present, $s$ when
either is the case, and $D$ at full histories. Put $V_\lambda$ when
some cell recorded with $\lambda$ in the history has its formula
$X(x)\land Y(y)$ true at the address point. As in \eqref{eq:record},
board commitments at $(o,p)$ coincide exactly with the entries of $p$.
Lemma~\ref{lem:prefix} gives all external board duties. Denote this
regular model by $Z$, its root by $z_0$.

\begin{proposition}\label{prop:construct}
If Eloise wins, $\Phi_B$ has an $\IK$ countermodel.
\end{proposition}
\begin{proof}
Only $d\ge2$ remains. Apply Lemma~\ref{lem:join} first for the $Y$
play over $Z$, then for the $X$ play over that product, taking the
intermediate start letter to be $s^Y$. In the resulting product
\[
                    (Z\times\mathcal H_r^Y)\times\mathcal H_r^X
\]
the flags $s^Y$ and $e^X$ coincide. Its root satisfies both external
lists, the $Y$ list by bounded projection. The first three clauses
of \eqref{eq:handoff} follow from the flag interpretation and
uniqueness at unspent completions.

Consider a point $((z,p),q)$ forcing both done flags and omitting $e^Y$.
Then $z=z_0$ and $p,q$ are complete. The commitments for $q$ hold
already at $((z_0,\blank),q)$ and persist to the given point. Those
for $p$ pull back along the projection. Every lower sample remains
available by varying the address point with both histories fixed.
Thus both guard tests imply their intended conditions, and
Lemma~\ref{lem:address} turns the projected board duties into
\eqref{eq:issue}. This proves $\mathsf{Issue}$.

Apply Proposition~\ref{prop:realiseone} to this regular product with
the joint list and start flag $s^X$. Attach the resulting model to
$Z$ by the edges $zR((z,p),q)$ for all $p,q$, as in the one-coordinate
construction. The idle pair witnesses failure of $\bx s^X$ at $z_0$,
and $s$ implies $e^Y$ at every target of the corresponding source.
All targets lie above the product root. This verifies $B_*$ at $z_0$,
where $s$ fails.
\end{proof}

Together with Corollary~\ref{cor:extract} this establishes
\eqref{eq:goal}. The profile construction of Section~\ref{sec:upper}
also gives a finite countermodel within the bound of
Theorem~\ref{th:sizes} for this very formula.

\section{Size, uniformity and sharpness}\label{sec:count}

\begin{lemma}\label{lem:cost}
For $d\ge1$ the formula $\Phi_B$ has depth exactly $d$. It can be
printed in polynomial time in the binary game input with $m,d$ in
unary. For fixed $d$ and a fixed tile alphabet it has $O_d(m)$ symbols
and $O_d(m\log(m+1))$ bits.
\end{lemma}
\begin{proof}
Remove repeated tile declarations first. Count a template with each
address place charged as one symbol, including one extra symbol per
test for conjunction. Write $t=|T|$. The board list has weight
$O((t+1)^2)$. There are at most quadratically many exclusions and
illegal letter pairs, each of constant template size. A response
costs $O(t+1)$ and occurs a bounded number of times in the remaining
tests. At depth one replacing each address place by a comparison and
adding the bit guards costs $O(m+1)$ per occurrence or test.
The explicit selector copies at most one letter per ordinary
occurrence and has $O(m+1)$ other clauses.

For $K_r$ the list $J_r$ has bounded weight independently of $r$.
The same holds for two copies in a joint list. The base case
therefore costs $O(m+1)$. In \eqref{eq:recselect} the public list
through rank $r+1$ has $2m+2+4r$ entries. Each short comparison
has bounded size, and each guard costs at most $O(m+1)$, including
the explicit last address at rank one. The list passed down to the
single recursive occurrence is always $J_r$. Hence for a single or
joint list of carry duties the cost through rank $r$ is
$O(r(m+r))$. The outermost board adds $O(m+d+(m+1)(t+1)^2)$.
The selector at the base has depth one. All checks at a given
level are propositional and a single enclosing box increases the
depth by exactly one. This proves the depth and symbol estimates
for ordinary tree syntax.

For uniformity, first print the opening part of each level in
descending order of rank, then the explicit selector and finally
the remaining checks in ascending order. No loop ranges over
$U_j$ for $j>0$. The loops for guards, copies and prohibitions
use the unary parameters, tile list and explicit tables. Names can
be represented temporarily by their kind, indices and number of
renamings. These keys have polynomial length and equality is tested
by scans. Number the names by first occurrence and substitute their
binary indices. Even rescanning the entire output for each occurrence
is polynomial. A formula of length $L$ thus costs $O(L\log(L+1))$
bits. These operations are implementable by the stacks of
Section~\ref{sec:prelim}, including a syntax check on the input.
Malformed games are sent to the empty word, which codes no formula.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{th:main} and~\ref{th:sizes}]
For $d\ge1$ compose the game construction of Lemma~\ref{lem:game}
with \eqref{eq:goal} and Lemma~\ref{lem:cost}. The printer is
polynomial in the \emph{whole} game description, including the unary
rank, with a degree independent of that rank. The composition thus
takes polynomial time at fixed $d$ and for a polynomial-height time
bound, and elementary time for an elementary-height time bound.
For depth zero use the narrow game of \eqref{eq:narrow} and print
the IPL formula
\[
                 \left(\bigwedge_{w\in\{0,1\}^{4m}}H_B[w]\right)\to s .
\]
The instantiation and prefix arguments in Section~\ref{sub:depthone}
apply directly. There are $2^{4m}=N^4$ instances and $N$ is polynomial
in the original input length. This proves hardness for nonvalidity
also at depth zero. For validity start with a machine for the
complement language. The reductions from machines always produce
well-formed formulas in the required fragment. The upper bounds are
proved in Section~\ref{sec:upper}.

For sharpness at $d\ge1$ it suffices to play the carry game alone.
Let $s$ be the start flag of $J_d$ and put
\begin{equation}\label{eq:carryfamily}
                      A_{m,d}= K_d(J_d;s)\to s .
\end{equation}
Take the address model of Section~\ref{sec:construction} on
coordinates $1,\ldots,d+1$, omitting $z'$ and its associated bit
letters. Make a fresh flag true exactly away from the all-blank
root. This model is regular through $d+1$ for that flag.
Lemma~\ref{lem:join} adds a play on $U_d$, giving a model regular
through $d$ for $s$ whose root forces $\mathcal E_d(J_d)$ and omits
$s$. Proposition~\ref{prop:realiseone} now makes $K_d(J_d;s)$ true
there. Conversely, in any refutation pass to a future forcing the
antecedent and omitting $s$. Proposition~\ref{prop:simultaneous}
and Lemma~\ref{lem:play} give $2^{n_d}=\ex{d+1}(m)$ incomparable
points above the refuting point. The count of Lemma~\ref{lem:cost}
gives depth exactly $d$ and $O_d(m)$ symbols.
Rescaling $m$ by a constant gives the asserted extremal order for
inputs with at most $n$ distinct subformulas.
\end{proof}

The location of the antichain will matter for the transfer to
transitive frames. A width bound on the whole model would not
suffice. For example, every refutation of
$\neg(\di p\land\di\neg p)$ gives incomparable modal witnesses
for $p$ and $\neg p$. Yet the formula fails on two points ordered
by equality, with universal modal relation and $p$ true at just
one point. Every intuitionistic cone in that model is a singleton.

There is also a linear propositional family. For $m$ moves and a
single possible answer take $C_i(u)=p_i^u$, $A=D=\top$, $e=\bot$
and $s=F_0$ in \eqref{eq:pregame}--\eqref{eq:playstep}.
The implication from the duties to $s$ fails on the binary prefix
tree with $p_i^u$ recording the $i$th bit. Indeed a missing bit can
be requested after extending to its position, as in the proof of
Lemma~\ref{lem:prefix}. Lemma~\ref{lem:play} gives $2^m$ incomparable
points in any refutation.

\section{Transitive frames}\label{sec:trans}

We separate two uses of fresh letters. The first distinguishes
consecutive levels from transitive shortcuts. The second imposes
arbitrary subformula definitions throughout a generated submodel.

\begin{lemma}[Level guards]\label{lem:guards}
Given $A$ of depth $d$, take fresh letters $t_1,\ldots,t_d$.
Let $\rho_i$ commute with the propositional connectives and atoms,
and put
\[
 \rho_i(\bx B)=\bx(t_{i+1}\to\rho_{i+1}(B)),\qquad
 \rho_i(\di B)=\di(t_{i+1}\land\rho_{i+1}(B)).
\]
Then
\[
 \IK\models A\quad\Longleftrightarrow\quad
 \IK\models\rho_0(A)\quad\Longleftrightarrow\quad
 \IKF\models\rho_0(A)\quad\Longleftrightarrow\quad
 \ISF\models\rho_0(A).
\]
The translation preserves depth and uses at most $3|A|$ symbols.
Both countermodel transformations use at most $d+1$ copies of
the original domain.
\end{lemma}
\begin{proof}
From any model for the guarded language construct a layered $\IK$
model. Use all points at each level $0,\ldots,d$, with the
original order inside each level only. From $(i,x)$ draw an edge
to $(i+1,y)$ just when $xRy$ and $y\V t_{i+1}$. The lifts survive
by persistence of the tags. At a level-$i$ copy, forcing $B$
agrees with forcing
$\rho_i(B)$ at the original point, whenever $\md(B)\le d-i$.
For a failure of the guarded box, a future of an untagged successor
may acquire the tag. Lift that future back by \eqref{B} to obtain
an actual edge to the tagged point from a source future. The other
cases follow directly by induction. This proves the first forward
implication. The next two are inclusions of validity.

Conversely copy a countermodel to $A$ at each level from zero to
$d$, preserving its order within each level. Only level $i>0$
carries $t_i$. Put copies of $R$ between consecutive levels and
take reflexive transitive closure. Both lifts hold by composition
and union. At level $i$ the only targets tagged $t_{i+1}$ are
the original immediate successors at the next level. Tags are
constant within levels. Neither loops nor longer paths can affect
the tests, and induction gives a counterexample to $\rho_0(A)$
at level zero.
\end{proof}

\begin{lemma}[Global definitions]\label{lem:global}
For $L=\IKF$ or $\ISF$ there is a polynomial-time reduction from
$\Val(L)$ to $\Val_2(L)$ using at most a linear number of symbols
in the size of a subformula table.
\end{lemma}
\begin{proof}
Introduce a name $p_B$ for each compound subformula of $A$.
Identify $p_B$ with $B$ for atoms and $\bot$. Let $H$ be the
conjunction of definitions
\[
 p_{B\circ C}\leftrightarrow(p_B\circ p_C),\qquad
 p_{\nabla B}\leftrightarrow\nabla p_B
 \quad(\circ\in\{\land,\lor,\to\},\ \nabla\in\{\bx,\di\})
\]
for all relevant subformulas. Output $(H\land\bx H)\to p_A$.
Genuine truth sets interpret the names in any countermodel.
In the other direction suppose $w\V H\land\bx H$. The set
\[
        \up w\ \cup\ \{y:\exists x\ge w\ (xRy)\}
\]
is closed under futures by \eqref{B} and under $R$ by transitivity.
On it $H$ holds everywhere, so induction proves that each name has
the truth set of the subformula it names. The formula has depth
at most two. If $n=|\subf(A)|$, each clause including its joining
conjunction costs at most twelve symbols, even retaining the
tautological definitions of atoms and $\bot$. Ending each list
with $\top$ gives at most $24n+10$ symbols overall. One can list
the subformulas by scanning the input tree, compare the corresponding
substrings, retain one copy of each, and number all names in the
output by order of first appearance. These scans take polynomial
time on binary words. For the level guards, counting enclosing
modalities gives the required tag index in polynomial time.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:transitive}]
Compose the guard translation with global definitions. Both maps
take polynomial time. By Theorem~\ref{th:main} the resulting
depth-two problem is $\PTower$-hard under polynomial-time reductions
and $\Tower$-hard under elementary reductions. Global definitions alone give
the reduction from arbitrary depth to each fixed depth bound at
least two. The reverse reduction checks the depth and passes through any
input meeting the bound. Failed syntax or depth checks can be sent
to a malformed string. This works also for the nonvalidity problems.

We prove a stronger statement about model size. For each proposed
elementary bound we exhibit formulas for which every transitive
countermodel exceeds the bound already in width.
Fix a height $k$ and polynomial $p$. Take $A_{m,k+1}$ from
\eqref{eq:carryfamily}.
Apply the two translations and number its letters. The result $C_m$
has depth at most two and $O_k(m\log(m+1))$ bits. It has a finite
reflexive transitive countermodel, by the finite-model bound,
the copy construction and the genuine valuation of the definitions.
Conversely, from \emph{any} transitive refutation of $C_m$, remove
the definitions at a future witnessing failure of the outer
implication. The first construction of Lemma~\ref{lem:guards} now
refutes the unguarded formula at level zero. Its antichain of
$\ex{k+2}(m)$ points lies above this point by construction, so is
entirely in level zero. Projection reflects the order on this level.
The original refutation therefore contains an antichain of that
same size. Writing $n_m$ for the bit length, for all sufficiently
large $m$ we have $p(n_m)<2^{2^m}$, whence
$\ex k(p(n_m))<\ex{k+2}(m)$. This proves the claim simultaneously
for both logics.

At depth one, every $\IK$ countermodel can be copied into two
levels with only consecutive edges. The resulting modal relation
has empty square, hence is transitive. This gives equality with
$\IKF$ at depth one. For $\ISF$ translate $\bx B$ to $B\land\bx B$
and $\di B$ to $B\lor\di B$ for propositional $B$. This expresses
the effect of reflexive closure on an $\IKF$ model, proving the
upper bound. Lemma~\ref{lem:guards} gives the lower bound.
\end{proof}

\section{Canonical rounds of propositional interpolation}\label{sec:rounds}

Modal depth bounds how far a formula can inspect an ordinary
$\IK$ model. There is a closely related complexity parameter even
when the eventual semantics is transitive. One can impose the local
modal conditions on names for a bounded number of successive levels
and eliminate the next level by uniform interpolation. We give an
exact translation of this test into $\IK$. In particular the expense
of explicitly computing large interpolants need never enter its
complexity analysis.

\subsection{The iteration}
A \emph{stock} $\mathcal S$ is a finite set of formulas headed
by a modality, closed under taking modal subformulas. We may store it as a
list of subformulas with repetitions, ignoring nonmodal entries and
identifying equal modal formulas. Give its members $\bx A_i,\di B_j$ fresh
names $b_i,d_j$. For a query $F$ over the stock, write $F^\#$ for
the IPL formula replacing its outermost modal subformulas by names.
Superscripts $X,Y$ denote atomisation into disjoint copies of the
alphabet, including the ordinary letters. We may also query an IPL
formula directly over the named alphabet. The stock is explicit,
or is taken to consist of the modal subformulas of the query.

We use uniform interpolants in $\IPL$~\cite{Pitts}, with the laws
\begin{equation}\label{eq:adj}
 C\ip\forall Y\,D\ \Longleftrightarrow\ C\ip D,\qquad
 \exists Y\,D\ip C\ \Longleftrightarrow\ D\ip C
                  \quad(C\text{ free of }Y).
\end{equation}
The interpolants contain only the uneliminated variables of $D$.
The laws permit fresh parameters in $C$. We describe the finite
construction used here, since Appendix~\ref{app:upper} also needs
witnesses with those parameters preserved.

\smallskip\noindent
\emph{Eliminating a block of letters.}
Fix an IPL model $M$ on the retained alphabet and let
$S=\subf(D)$. A label $c\subseteq S$ proposes the true subformulas
at a point. Use Boolean combinations of local forcing tests over
the retained alphabet. Such a combination is a finite disjunction
of conditions $x\V A,\ x\nv B$, by disjunctive normal form. Its
failure everywhere above $x$ is expressed by the IPL conjunction
of the corresponding $A\to B$. Thus testing existence or universality
at futures again gives Boolean combinations of forcing tests.
In the universal case one obtains a single IPL formula by excluding
the complementary combination.

Define $G_0(x,c)$ to be false. Given $G_j$, let $H_j(x,c)$ require
agreement with $x$ on retained letters in $S$, the local truth
tables for $\bot,\land,\lor$, and closure under modus ponens for
each implication in $c$. Impose no local test on eliminated letters.
For every $A\to B$ in $S\setminus c$ require either $A\in c$ and
$B\notin c$, or
\[
  \exists y\ge x\ \exists c'\supseteq c\quad
  G_j(y,c')\ \land\ A\in c'\ \land\ B\notin c'.
\]
Here and below labels range over subsets of $S$. Put
\[
 G_{j+1}(x,c)=H_j(x,c)\land
 \forall y\ge x\bigl(H_j(y,c)\ \lor\
             \exists c'\supseteq c\ G_j(y,c')\bigr).
\]
All these tests have the indicated Boolean form.

In a joint model, its actual label $c$ at $x$ passes $G_j$ on the
reduct whenever $j>|S\setminus c|$. Indeed, a false implication
without a local witness requires a strictly larger label, which
passes $G_{j-1}$ by induction. The same argument applies at futures
retaining $c$, and a strict increase there again allows the smaller
budget. Conversely use all triples $(x,j,c)$ passing $G_j$, ordered
by the point and inclusion of the label, ignoring $j$. Projection
to $M$ is bounded. In the first alternative at a future in the
definition of $G_{j+1}$, the same label works there at budget $j+1$
since the universal condition persists. The second alternative
already supplies a lift. Pull back retained letters and use label
membership for eliminated ones. Induction on subformulas proves
the proposed truth values. An implication in the label belongs
to every larger label, where local closure gives its consequent
whenever its antecedent holds. A missing implication has a witness
by the local test.

Take $j=|S|+1$. For $\forall Y\,D$ exclude, at all futures, a
passing label missing $D$. For $\exists Y\,D$ require, at all
futures, a passing label containing $D$. These are IPL formulas
by the Boolean construction. The universal implies $D$ in every joint model by the actual-label
property. If $C\ip D$, a failure of the universal at a point
forcing $C$ would realise a counterexample over a future there
by the triple construction. This is impossible by persistence
and bounded projection. Dually $D$ implies the existential by
persistence and the actual-label property. Whenever the existential
holds at $x$, the triple construction gives a witness for $D$
over $x$ itself. Thus $D\ip C$ implies that the existential entails
$C$. This proves \eqref{eq:adj}, with every retained parameter
pulled back along the bounded map, including letters absent from $D$.

\smallskip\noindent
\emph{The edge conditions.}
For $\IKF$ use the edge formula
\begin{equation}\label{eq:edge}
 P(X,Y)=\bigwedge_i(b_i^X\to(A_i^Y\land b_i^Y))
        \land\bigwedge_j((B_j^Y\lor d_j^Y)\to d_j^X).
\end{equation}
For $\IK$ omit $b_i^Y$ in the conjunction and $d_j^Y$ in the
disjunction. Define $E_0=\top$ and
\begin{align}
 K_k&=P(X,Y)\land E_k(Y),\nonumber\\
 U_i^k(X)&=\forall Y(K_k\to A_i^Y),\qquad
 V_j^k(X)=\exists Y(K_k\land B_j^Y),\nonumber\\
 E_{k+1}(X)&=E_k(X)\land\bigwedge_i(U_i^k\to b_i^X)
                     \land\bigwedge_j(d_j^X\to V_j^k).
                                                    \label{eq:round}
\end{align}
Each $E_k$ uses only names. Repeating a clause or conjoining
$\top$ for a nonmodal entry has no effect up to IPL equivalence,
by induction on the stages and \eqref{eq:adj}. The question in $\Round_L(F,r)$
is whether $E_r(X)\ip F^X$ for the iteration of $L$, with the
stages given implicitly. The binary problem uses the stock of $F$
and prefixes its code by $1^r0$. An explicit larger stock can
equally be used. To realise it as the query's own stock, conjoin
$C\to C$ for each additional modal member $C$. These conjuncts
remain tautologies after atomisation. Put
\[
 r_{\mathcal S}(F)=\min\{r:E_r(X)\ip F^X\},\qquad
 h(\mathcal S)=\min\{r:E_r\ip E_{r+1}\}.
\]
An empty minimum is infinity. The stages strengthen monotonically
and any equality up to IPL equivalence persists by \eqref{eq:adj}.
Consequently every finite first-success index is at most the first
plateau, whenever there is one.

\subsection{A modal presentation of a round}
Treat the names as ordinary letters in $\IK$. Let $\delta$ conjoin
\begin{equation}\label{eq:delta}
 b_i\leftrightarrow\bx A_i^\#,\qquad d_j\leftrightarrow\di B_j^\#
\end{equation}
for all indices. For the iteration of $\IKF$ also include
$b_i\to\bx b_i$ and $\di d_j\to d_j$. Put
$\Theta_0=\top$ and $\Theta_{r+1}=\delta\land\bx\Theta_r$.
This has the meaning of $\bigwedge_{a<r+1}\bx^a\delta$ and uses
one copy of $\delta$ per positive level.

\begin{theorem}[Bounded unrolling]\label{th:unroll}
For either iteration and every $r$,
\begin{equation}\label{eq:unroll}
 E_r(X)\ip F^X\quad\Longleftrightarrow\quad
                     \IK\models\Theta_r\to F^\# .
\end{equation}
The formula on the right has depth at most $r$ and polynomial
length for unary $r$. Failure on the left has a witness on an
$\IK$ frame layered from $r$ down to $0$, with edges only to the
next lower layer, $\delta$ throughout positive layers and $F^\#$
false at a point in the top layer.
\end{theorem}
\begin{proof}
First prove $\Theta_k$ entails $E_k$ pointwise in any $\IK$ model.
The base is immediate. Suppose $w\V\Theta_{k+1}$. By induction
$w\V E_k$. Consider the IPL preorder of pairs $(x,y)$ with
$x\ge w$ and $xRy$, ordered componentwise. Interpret $X$ at $x$
and $Y$ at $y$. Both projections preserve and reflect IPL truth on
their respective alphabets by \eqref{F} and \eqref{B}. At every
pair $P$ holds by $\delta$ throughout the source cone. Every second
component satisfies $\Theta_k$ and hence $E_k$, so $K_k$ holds.
If there are no such pairs the statements about all pairs are
vacuous.

If $x\ge w$ forces $U_i^k$, then
$U_i^k,K_k\ip A_i^Y$ gives the operand on every edge out of every
future of $x$. Thus $x$ forces $\bx A_i^\#$ and hence $b_i$.
If $x\V d_j$, take the corresponding diamond witness and use
$K_k,B_j^Y\ip V_j^k$ to get $V_j^k$ at $x$. This completes the
induction and proves the forward implication in \eqref{eq:unroll}.

For the converse we use compactness for signed requirements of
the form $x\V A$ or $x\nv A$. Here is the construction, also used
for modal requirements below. Given a finitely satisfiable family,
choose for each finite list of its requirements a pointed model
satisfying that list. Extend the filter
generated by the sets of lists containing a given requirement to
an ultrafilter. On the product of the domains use the order, modal
relation and valuations holding on an ultrafilter set of coordinates.
The two lifts hold by choosing witnesses on that set and arbitrary
points elsewhere. Forcing is coordinatewise modulo the ultrafilter.
In the induction, a failure of implication or box on a large set
supplies a sequence of counterexamples there, and a true diamond
supplies a sequence of witnesses. Conversely any such sequence yields
the corresponding coordinate statements on a large set. The sequence
of designated points meets every requirement.

At level $k$ for $0\le k\le r$ take all \emph{realised} IPL theories
in the named alphabet containing $E_k$. A theory consists of all
IPL formulas true at some point. Order theories by inclusion within
each level. IPL forcing is membership, since an implication missing
from a theory has a counterexample at a future of a realising point.
The resulting larger theory still contains $E_k$. A counterexample
to the left side of \eqref{eq:unroll} thus supplies a top point.
Join $x$ at level $k+1$ to $y$ at level $k$ whenever a realised
joint theory $J$ on $X,Y$ contains $P$ and has projections exactly
$x,y$.

For \eqref{F}, suppose $x'\supseteq x$. Seek a realised extension
of $J$ with $X$-projection exactly $x'$. For a finite test conjoin
the required members of $x'$ as $D$ and disjoin the forbidden
nonmembers as $C$. Then $D\to C\notin x'$, hence $D\to C\notin x$.
At a future of a realisation of $J$ we can therefore force $D$
and miss $C$ while retaining all of $J$. Signed compactness gives
the desired extension, whose other projection extends $y$.
Interchanging the alphabets proves \eqref{B}.

If $b_i\notin x$, then $U_i^k\notin x$. The universal witness
construction gives a joint point over a future of a realisation
of $x$ failing $K_k\to A_i^Y$. Pass to a future forcing $K_k$
and missing $A_i^Y$. Its two theories give an offending edge out
of an extension of $x$. If $d_j\in x$, then $V_j^k\in x$.
The existential construction realises $K_k\land B_j^Y$ with
$X$-theory \emph{exactly} $x$, so this edge starts at $x$ itself.
In each case the target contains $E_k$. The remaining directions
of \eqref{eq:delta} and the propagation clauses follow from $P$ on
all edges. Hence $\delta$ holds throughout the positive levels,
which gives $\Theta_r$ at the designated top point.
\end{proof}

\begin{corollary}\label{cor:eventual}
For $L\in\{\IK,\IKF\}$ and any stock containing the modal subformulas
of $F$,
\[
                  L\models F\quad\Longleftrightarrow\quad
                         \exists r\ (E_r\ip F^\#).
\]
For the $\IK$ iteration $r=\md(F)$ suffices for validity and
$h(\mathcal S)\le\max_{A\in\mathcal S}\md(A)$, with the empty
maximum taken as zero. For the stock of $\bx^d\top$ we have
$h(\mathcal S)=d$.
\end{corollary}
\begin{proof}
Genuine truth sets interpret names so that $\delta$ holds everywhere
on the relevant frames. For $\IKF$ use transitivity and \eqref{B}
to see that a box passes to a successor, and transitivity for the
diamond clause. Thus any successful round implies validity.

For $\IK$ fix $B$ over the stock with $\md(B)\le r$.
At every point forcing $\Theta_r$ the formulas $B$ and $B^\#$ agree. Induct on $B$, using persistence
for implication and decreasing the budget at a modal step. This
proves the query assertion. At the maximum stock depth all names are
therefore genuine throughout the current upward cone. Since genuine
interpretations satisfy every $E_k$, the same is true at the point
for any IPL formula $E_k$ in the names so interpreted. Apply
Theorem~\ref{th:unroll} with the named query $E_{r+1}$ to get the
plateau. For sharpness take the stock of $\bx^d\top$ and fix $k<d$.
On a chain of $k+1$ points, with identity preorder and only
consecutive modal edges, set the name for $\bx^j\top$ true exactly
when at least $j$ edges remain. At each nonterminal point all
definitions hold, so the root forces $\Theta_k$. It misses the name
for $\bx^{k+1}\top$, which follows at round $k+1$ by the query
assertion. Thus every step before $d$ is strict.

For $\IKF$ suppose all rounds fail. For each $r$ the theorem
gives a point satisfying $\Theta_r$ and failing $F^\#$. Since
$\Theta_r$ entails all earlier unrollings, signed compactness
gives a single point satisfying them all and still failing $F^\#$.
The property of forcing every $\Theta_r$ is inherited by futures
and by modal successors, the latter by the defining recurrence.
Consequently $\delta$ holds throughout the generated part.

Replace $R$ by its nonempty transitive closure. The two lifts
iterate. Along any nonempty path from a point with $b_i$, the
name passes along the path and its last target has $A_i^\#$.
A path ending at a point with $B_j^\#$ passes $d_j$ back to its
start. Old witnesses to true diamonds and missing boxes survive,
and the operands are propositional over the names. The equivalences
\eqref{eq:delta} therefore still hold on the generated part.
Induction on subformulas gives a genuine $\IKF$ counterexample.
\end{proof}

\begin{theorem}\label{th:roundhard}
For either iteration $\Round_L(-,r)$ is polynomial-time
interreducible with $\Val_r(\IK)$, uniformly in unary $r$.
The same pair of maps works for both polarities and every common
restriction on the budget. The test is $\PS$-complete at zero,
$r$-$\ES$-complete at each fixed
$r\ge1$ and, for unary input budgets, $\PTower$-complete under
polynomial-time reductions and $\Tower$-complete under elementary
reductions. The corresponding results hold for failure of the test
and nonvalidity.
\end{theorem}
\begin{proof}
One direction is Theorem~\ref{th:unroll}. For $\IK$ the other
direction follows from Corollary~\ref{cor:eventual}. For the
$\IKF$ iteration send $A$ of depth at most $r$ to $\rho_0(A)$
of Lemma~\ref{lem:guards}, with the same budget. If $A$ is
$\IK$-valid, so is $\rho_0(A)$ and its atomisation follows under
$\Theta_r$ by the same depth induction. Conversely success implies
$\IKF$-validity of $\rho_0(A)$, hence $\IK$-validity of $A$.
The transformations work uniformly on pairs. In the direction
from a round test, emit the nested form of $\Theta_r$ and number
letters by a dictionary of the original strings and the modal
subtrees. In the reverse direction check $\md(A)\le r$ before
emitting the guarded or unchanged query. The budget field is copied
in both directions. Each scan, substring comparison and renaming
has polynomial cost, and invalid input can be mapped to the empty
word. Hence the same reductions work with any common restriction
on budgets, for both polarities. With the budget in unary, discard
the prefix after unrolling and apply the unrestricted $\IK$ algorithm.
For the reverse reduction prefix the query obtained from $A$ by the
budget $r=\md(A)$. The unrestricted problems are therefore
polynomial-time interreducible, and both tower classifications
follow from Theorem~\ref{th:main}.
\end{proof}

\subsection{A depth-two reduction preserving every round}
For the transitive iteration one can strengthen Lemma~\ref{lem:global}.
The input to a round test can have depth two even if its budget is
arbitrarily large.

\begin{proposition}\label{prop:flatten}
For the $\IKF$ iteration, introduce fresh ordinary letters $p_i,q_j$.
Write $C^*$ for $C$ with each outermost $\bx A_i,\di B_j$ replaced
by $\bx p_i,\di q_j$, respectively. Define
\[
 H=\bigwedge_i(p_i\leftrightarrow A_i^*)\land
   \bigwedge_j(q_j\leftrightarrow B_j^*),\qquad F'=\bx H\to F^* .
\]
Read the two blocks of equations in $H$ as a single list with
terminal conjunction unit $\top$. Take the new stock to be $\{\bx p_i:i\}\cup\{\di q_j:j\}\cup\{\bx H\}$. Then for
every $r$ the old test on $F$ and the new test on $F'$ agree.
The translation has polynomial time and linear symbol size in the
query and the list of atomised matrices. If the old stock is that
of $F$, the new one is that of $F'$.
\end{proposition}
\begin{proof}
Identify the old names with those of $\bx p_i,\di q_j$, and call
the name of $\bx H$ by $z$. Suppose an old test fails. Use the
layered model of Theorem~\ref{th:unroll}. Interpret $p_i,q_j$
by the persistent truth sets of $A_i^\#,B_j^\#$ at every layer,
and put $z$ everywhere. Then $H^\#$ in the new alphabet holds
throughout. The new $\delta$ holds at all positive levels, and
$z\to F^\#$ fails at the old witness.

Conversely take a layered witness for the new failure and move
within its top layer to a point forcing $z$ and failing $F^\#$.
At every positive layer reached from that point, $z$ propagates
to successors and imposes $H^\#$ there, including at layer zero.
This remains true on taking any intuitionistic futures. Hence at
every reached point of positive budget, including the starting point,
all successors of all futures interpret $p_i,q_j$ by the old matrices.
The new $\delta$ implies the old $\delta$ there. This gives the old
failure by Theorem~\ref{th:unroll}, also for $r=0$ when no conditions
are needed.

Each original modal occurrence is either outermost in $F$ or
outermost in the operand of its nearest enclosing modality. Thus
all the required new modal subformulas occur. Replacing inner
modalities cuts the syntax tree into pieces, and only one piece
per distinct modal head is needed. More explicitly, collapse
each maximal modal subterm to its two-symbol proxy in the outer
formula and in each selected matrix. Each nonmodal symbol belongs
to at most one retained piece. Each modal occurrence costs at most
two proxy symbols. The two copies of a matrix in its equivalence
and the joining conjunction then give the bound $N=10|F|+5$ for
the output when the stock is that of $F$. Indeed the total size
of all pruned pieces before duplicating matrices is at most
$2|F|$, and each equation with its conjunction costs six more
symbols beyond twice its matrix. Numbering by first occurrence
gives at most $(2\lfloor\log_2N\rfloor+6)N$ bits. The new name
for $\bx H$ is distinct from the proxies, since $H$ is a conjunction
terminated by $\top$, never a single letter. The size of the
duplicate-free modal stock therefore increases by exactly one.
Repeated scans comparing subtrees and numbering the output implement
this single translation in polynomial time independently of $r$.
\end{proof}

\begin{corollary}\label{cor:boundcutoff}
The complexity statements of Theorem~\ref{th:roundhard} for $\IKF$
hold even with queries of depth at most two. If all $\IKF$-valid
formulas of depth at most two and length $n$ in symbols succeed by
some common elementary budget $e(n)$, then $\Val(\IKF)$ is
$\Tower$-complete under elementary reductions.
\end{corollary}
\begin{proof}
Compose the reduction to the transitive test with
Proposition~\ref{prop:flatten}. In the other direction check the
depth restriction before unrolling. Both maps retain the budget
on well-formed instances, independently of the polarity. For the
second claim first reduce an arbitrary formula to depth two by the
global definitions of Lemma~\ref{lem:global}. A fixed-height
tower over a monotone polynomial in the input length dominates
$e$ evaluated at the translated size. Success persists at larger
budgets. Print this majorant in unary. The hypothesis and
Corollary~\ref{cor:eventual} give equivalence with the resulting
test, to which Theorem~\ref{th:roundhard} applies. Elementary
preprocessing preserves $\Tower$, and Theorem~\ref{th:transitive}
supplies hardness.
\end{proof}

\section{The Lean mechanisation}\label{sec:lean}

The accompanying development uses Lean~4.19.0~\cite{Lean} and its
standard library. The single import \texttt{IK} covers this paper
including all three appendices. The package has no external Lean
dependencies. The complexity
classifications of Theorems~\ref{th:main}, \ref{th:transitive}
and~\ref{th:roundhard} have no implementation or interpolation
hypotheses. Names beginning with \texttt{Audit} in this section
are absolute. Other names are relative to the namespace \texttt{IK}
unless a module is specified. Adjacent declarations in a single
table entry share the same namespace.

\begin{table}[htbp]
\caption{Entry points for checking the statements of the paper.}
\label{tab:lean}
\centering\small
\begin{tabular}{@{}ll@{}}
\toprule
Result & Lean declaration\\
\midrule
Theorem~\ref{th:main}, both polarities and heights & \texttt{Paper.main\_both}\\
Theorem~\ref{th:sizes}, all bounds & \texttt{Paper.quantitative}\\
Theorem~\ref{th:sizes}, countermodel bound & \texttt{Shared.models}\\
Theorem~\ref{th:sizes}, every refuting cone & \texttt{AuditWidth.sharp\_binary\_cone}\\
Theorem~\ref{th:transitive}, complexity & \texttt{Paper.transitive\_both}\\
Theorem~\ref{th:transitive}, depth-two width & \texttt{Main.binary\_width}\\
Lemma~\ref{lem:game}, fixed and unary rank & \texttt{Paper.boards\_both}\\
Game equivalence, finite model and width & \texttt{Paper.square}\\
Theorem~\ref{th:unroll}, unrolling & \texttt{Established.unrolling}\\
Theorem~\ref{th:unroll}, layered witness to failure & \texttt{failure\_layers} in \texttt{IK.RoundLayers}\\
Corollary~\ref{cor:eventual}, query criterion & \texttt{AuditStocks.validity}\\
Corollary~\ref{cor:eventual}, plateau and sharpness & \texttt{AuditStocks.ik\_plateau}, \texttt{sharp\_plateau}\\
Theorem~\ref{th:roundhard}, including uniformity & \texttt{Paper.budgets\_both}\\
Proposition~\ref{prop:flatten}, translation and equivalence & \texttt{Round.Distinct.program}, \texttt{preserved}\\
Corollary~\ref{cor:boundcutoff}, conditional upper bound & \texttt{Complexity.ceiling}\\
Appendix~\ref{app:upper}, signed interpolation & \texttt{Polarity.lyndon}\\
Theorem~\ref{th:plateau}, both lifting hypotheses & \texttt{AuditStocks.both\_plateaus}\\
Theorem~\ref{th:few}, all three families & \texttt{AuditStocks.three\_families}\\
Theorem~\ref{th:exact}, exact first success & \texttt{Exact.family}, \texttt{binary\_rounds}\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Which problems are formalised?}
A formula \texttt{F} is parameterised by its type of letters. This
allows the intermediate constructions to distinguish public letters,
private flags and successive copies by their constructors.
\texttt{Valid} quantifies over models and points satisfying the frame
conditions of Section~\ref{sec:prelim}. The formal definition permits
an empty carrier, which contributes no pointed counterexamples.
The equivalence with a separate definition of forcing on nonempty
frames is \texttt{AuditClaims.valid}. The final languages use
natural-number letters and \texttt{Resource.Input.bits}. For example,
the type of the main classification, with namespaces opened, is
\begin{verbatim}
theorem main_both (v : Bool) :
    (forall d, SpaceComplete d (Input.Fragment v d)) /\
    TowerComplete (Input.Language v) /\
    PolyTowerComplete (Input.Language v)
\end{verbatim}
Here \texttt{true} selects validity, \texttt{false} nonvalidity.
The depth parameter is an upper bound. A round query is the
unary budget, a zero delimiter and the binary formula. In
\texttt{Paper.budgets\_both} a Boolean selects the iteration, with
\texttt{true} for $\IKF$. The result covers unrestricted queries and
the version restricting the transitive iteration to depth at most
two. In \texttt{AuditClaims.UniformPair} the two transducers are
quantified before both the polarity and the predicate on budgets.
In particular, neither transducer has access to that predicate.

\subsection{Machines and height parameters}
The machine record in \texttt{Resource.Device} extends a format
also used for alternating machines. Its deterministic execution
always takes the same branch bit. In \texttt{AuditMachine.Control}
there is no branch argument. The state and symbol types come with
exhaustive finite lists. The theorem \texttt{AuditMachine.trace}
identifies the original execution predicate with first halt,
legality at the origin and a bound on every visited position in
this deterministic presentation. Conversely every such control
defines a device. In particular \texttt{AuditMachine.spaceClass}
and \texttt{AuditMachine.reduces} give equivalences for the fixed
space classes and for total many-one reductions, including the
blank suffix of the output.

The arithmetic of \eqref{eq:towercompare} is proved in the module
\texttt{IK.AuditHeight}. The theorems
\texttt{AuditHeight.towerTime\_effective} and
\texttt{AuditHeight.elementaryReduction\_iff} give the corresponding
classes using $F_3$ and fixed iterates of $F_2$.
The formulation of Theorem~\ref{th:main} using the deterministic
control and nonempty frames is split between
\texttt{AuditClaims.ik} and \texttt{AuditPolynomial.ik}.

The definition \texttt{Resource.PolyTowerTime} uses the height
$(n+2)^k$. Its equivalent polynomial formulation is
\texttt{Resource.polyTowerTime\_height}. For $\PTower$ we work
in the namespace \texttt{AuditPolynomial}.
The lemma \texttt{short\_tower} builds the unary padding with a
polynomial bound on the number of exponentiations. In
\texttt{pre\_small} the construction runs after a polynomial-time
translation. For hardness, \texttt{fast} specialises
\texttt{Resource.Device.uniform} at outer index zero. This is the
$j=0$ case of Lemma~\ref{lem:game}, so the rank written in unary
is polynomial and the resulting map runs in polynomial time.

\subsection{The indexed machines}
Theorem~\ref{th:sizes} is collected in \texttt{Paper.quantitative}.
The input in \texttt{IndexedZero.input} represents the shared stock
on both machines. For the time bound, \texttt{Indexed.timedAnswer}
reads the depth at the root and charges one transition for the
dispatch. \texttt{IndexedZero.sharp} proves the bound for the
depth-zero deletion machine. For space at every depth and for time
at positive depth we use \texttt{Indexed.step}, the instruction table
in \texttt{IK.IndexedProgram}. Its commands contain only addresses,
counters, tags, lists, trees and continuations. The program has no
access to the formula type or to the semantic predicate on forests.

The proof follows Section~\ref{sub:indexed}.
The lemma \texttt{Indexed.answer} proves correctness of the bounded
forest recursion. The transition proofs for generation and verification
are \texttt{Indexed.generate} and \texttt{Indexed.verify\_run}.
The judgement \texttt{Indexed.Eval} bounds the height of a derivation
of instructions. This height occurs only in the proof.
\texttt{Indexed.Eval.runtime} relates it to the deterministic run of
the stack interpreter. The invariant \texttt{Indexed.Store.Room}
is preserved by each successor instruction in
\texttt{Indexed.Store.preserve}. The theorem
\texttt{Indexed.storage\_with\_input} bounds the size of every
configuration up to the first halt. Finally \texttt{Indexed.sharp}
gives one pair of constants before quantifying over the query or
its alphabet. The earlier analysis in \texttt{Main.quantitative}
concerns numerical annotations on the diagram procedures. The
verification script checks that the proof of
\texttt{Paper.quantitative} is independent of those annotations.

\subsection{The binary languages}
The class results use \texttt{Resource.Device}.
The hardness quantifier ranges over all languages accepted within the
specified machine bound. Reductions include the cost of obtaining
the binary output.

The proof of membership at fixed depth compiles the bounded search
of Section~\ref{sub:binary} in \texttt{Arena.Program.fragment\_space}.
The unrestricted proof \texttt{Matrix.binary\_time} uses finite
certificates. For reductions, \texttt{Emit.printer} constructs the
word for a board. Finite-control stack compilation and the tape
simulation are proved in the development, including the cost of the
output track. Thus the statements about tape machines are independent
of translating the sharp indexed operation counts into tape steps.

\subsection{How the constructions correspond}
The reduction starts with the row construction. In
\texttt{Machine.Midpoint.correct} a row fixes the midpoint before
the challenge in the next row. This is the order of quantifiers
used in \eqref{eq:midpoint}. At the level of formulas,
\texttt{Play.extract} reads the replies from a refutation.
The arithmetic needed to read two addresses from one play is
isolated in \texttt{Carry.successor} and \texttt{Carry.wrap}.

The principal theorem about the reduction is \texttt{Paper.square}.
Its natural-number argument $k$ denotes paper depth $k+1$.
For the very same output of \texttt{Rank.Board.emit} it proves
the depth equality, the equivalence with a winning strategy, the
bounded finite witness and the lower bound on every refuting cone.
The game predicate takes the \emph{logarithm} of the side as argument,
so the input to it is $\ex{k}(m)$ and the side is $\ex{k+1}(m)$.
For instance, take $m=2$ and $k=1$. The play of
Section~\ref{sub:qualification} describes a move from column $7$
to column $8$ on a $16$ by $16$ board. The formula has depth two,
and each refutation contains an antichain of $2^{256}$ points.

In the one-coordinate recursion \texttt{Rank.addr} starts at rank
zero, corresponding to $X_1$. A list of tests satisfies
\texttt{Rank.Pure} when its templates have modal depth zero.
The semantic predicate \texttt{Rank.All} quantifies over the
external instances. The formula \texttt{Rank.compile} contains
only the short tests. In the proof of \texttt{Rank.extraction} the
induction over a list of words in \texttt{Rank.gatherAll} collects
all required instances at a single future. This second induction
is on the semantic side of the argument. Its list is never supplied
to the printer. The converse under regularity is \texttt{Rank.realize}.
The latter returns a bounded embedding of the input order, so that
adding the next modal layer preserves the propositional facts needed
by the previous one. The two-coordinate step is
\texttt{Rank.simultaneous} in one direction and
\texttt{Rank.Pair.realize\_pair} in the other.
For convenience the formal model uses optional natural-number
coordinates and can contain unused indices. The finite product in
Section~\ref{sec:construction} retains just the relevant coordinates
and visible bits. The finite-model bound is proved independently by
profiles.

For the width result, \texttt{Rank.query} with argument $k=d-1$
gives the simpler formula \eqref{eq:carryfamily}. Before numbering
the letters, \texttt{Rank.syntax\_bound} gives
\[
        \lvert A_{m,d}\rvert \le d\bigl(600000m+400000+40(d-1)\bigr)+2 .
\]
The lemma \texttt{Rank.harvest} supplies the location of every
member of the antichain. In \texttt{AuditWidth.sharp\_binary\_cone}
we pull the valuation back along the numbering while keeping the
worlds and the order fixed. The resulting statement for binary
formulas thus places all the points above the specified refuting
point. This is precisely what \texttt{Rank.protected\_width}
needs to keep the antichain on one level after guarding.
The two-point example in Section~\ref{sec:count} is formalised in
\texttt{AuditWidth.wide\_without\_cone}.

The construction of uniform interpolants is formalised in
\texttt{Uniform.pitts}. The theorem \texttt{AuditStocks.explicit\_stock}
verifies the augmentation by tautologies simultaneously for all
budgets and both iterations. The theorem
\texttt{AuditStocks.permanent} proves that a plateau persists.
For the conditional estimates of Appendix~\ref{app:upper},
\texttt{Lifting.plateau} and \texttt{Lifting.no\_condition} are
applied with the concrete interpolants, counting only distinct
modal heads.

The stock conditions of Section~\ref{sec:rounds} are
\texttt{Stock.Closed} and \texttt{Stock.Scoped}. The first concerns
the operands of the modal formulas in the stock, the second the
query. For Appendix~\ref{app:upper} we prove the two instances of
Lyndon interpolation in \texttt{Polarity.lyndon} directly from
the semantics. Here is the argument behind the formalisation.
In Lean a realised theory records the entire truth set at a model
point. Pair a realised theory $x$ on $X$ with a realised theory $y$ on
$X,Y$ whenever
\[
             x^+\subseteq y^+,\qquad y^-\subseteq x^-,
\]
where the signs restrict both theories to the corresponding
formulas in the $X$-names. If only the first inclusion holds,
extend $x$ by the negative formulas of $y$, avoiding every positive
formula absent from $y$. A finite obstruction would yield in $x$
an implication from a conjunction of the former to a disjunction
of the latter. This implication is positive and would belong to
$y$, a contradiction. Signed compactness gives the extension.
The other inclusion admits the dual construction.
Consequently both projections lift extensions, so reading $X$ at
$x$ and $Y$ at $y$ preserves propositional truth on the respective alphabets.

For instance, let the IPL formula $D$ over $X$ entail $K_k\to A_i^Y$. If the
positive consequences of $D$ did not entail this test, take $y$
satisfying all of them and refuting the test. By compactness choose
$x$ satisfying $D$ and omitting all positive formulas absent from
$y$, and extend it as above. The paired model still refutes the
test, since the box names pass from $x$ to $y$ and the diamond
names from $y$ to $x$ in \eqref{eq:edge}. This contradicts the
entailment. Compactness now gives a finite conjunction of positive
consequences as interpolant. The argument for $K_k\land B_j^Y$
is dual. The two constructions are \texttt{Polarity.positive}
and \texttt{Polarity.negative}.

For Theorem~\ref{th:exact}, \texttt{Exact.family} gives the validity,
depth and size of the formula together with the threshold for its
own stock. In particular, \texttt{Exact.binary\_rounds} gives failure
at~16 and success at~17 when $n=2$.

\texttt{Complexity.ceiling} has the explicit premise
that a bound on successful depth-two tests exists with the growth
condition of Corollary~\ref{cor:boundcutoff}. The mechanisation leaves
that premise open.

\subsection{Reproducing the checks}
The \href{https://github.com/anupamdas/ik-complexity}{repository}
contains the full development, including the appendices.
With Git and Lean~4.19.0 (as specified in \texttt{lean-toolchain}), run
\begin{verbatim}
git clone https://github.com/anupamdas/ik-complexity.git
cd ik-complexity
lake clean
bash verify.sh
\end{verbatim}
The script builds the full import graph, runs \texttt{Examples.lean}
and then \texttt{Audit.lean}. The audit checks the logical
dependencies and verifies that the proof of Theorem~\ref{th:sizes} uses both
instruction tables and the storage bound.
Finally \texttt{Replay.lean} rechecks
all safe declarations added to a fresh \texttt{Std} environment,
module by module with the Lean kernel. It compares the types and
bodies with the original declarations and checks the reachable
axioms, including those of private and generated theorems.
After the build, run \texttt{lake env lean Check.lean}.
The supplied \texttt{Check.lean} includes the following commands.
\begin{verbatim}
import IK
#check IK.Paper.main_both
#check IK.Paper.quantitative
#print axioms IK.Paper.quantitative
#check IK.Paper.budgets_both
#check AuditWidth.sharp_binary_cone
#print axioms IK.Paper.main_both
#print axioms IK.Polarity.lyndon
#print axioms IK.Exact.family
\end{verbatim}
The clean build and kernel replay found only the axioms
\texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. No admitted proofs or additional axioms
are required.

\section{Consequences and further questions}\label{sec:end}

The proofs identify different reasons for a large search space.
In $\IK$ a short formula can require an independent commitment at
every position in a word whose length is a tower. Even if every
completed word is acceptable, distinct choices give incomparable
points. In $\IKF$ a single box imposes definitions throughout the
modally reachable part of a model. Bounding the syntax depth above one therefore gives no
corresponding simplification of validity.

Theorem~\ref{th:roundhard} separates the cost of a bounded test from
the problem of finding a sufficient budget. Three questions remain.
Is $\Val(\IKF)$ in $\Tower$? Is there an elementary bound on
$r_{\mathcal S}(F)$ for valid formulas with their subformula stocks?
Is there even a primitive recursive such bound? An affirmative answer
to the second question answers the first by
Corollary~\ref{cor:boundcutoff}. A primitive recursive bound suffices
for a primitive recursive decision procedure, by \eqref{eq:treecount}
and Theorem~\ref{th:unroll}. The reverse implications would require a
separate argument about the efficiency of this iteration.

The appendices quantify the second problem. Appendix~\ref{app:upper}
gives conditions for a uniform plateau. Appendix~\ref{app:few}
shows that even five modal subformulas can force exponentially many
rounds, independently of the depth parameter. Appendix~\ref{app:exact}
gives a doubly exponential exact count for a linear-size family.
These statements refer to the $\IKF$ iteration throughout.

\section*{Declaration on the use of artificial intelligence}
ChatGPT (OpenAI) prepared this manuscript for Anupam Das in response
to his research questions and directions. Its contributions include
the mathematical constructions and proofs, the Lean development,
the text, figures, bibliography and supplementary Python program.
This revision follows the formalisation, in particular the carry
construction of Sections~\ref{sec:extract}--\ref{sec:construction}.
The scope of the kernel checks and the conventions connecting the
formal statements with this paper are described in
Section~\ref{sec:lean}. The mathematical interpretation of the
definitions and the correspondence of the exposition with the formal
proofs remain matters for independent review. The Python program
concerns two examples in a separate finite presentation of
Appendix~\ref{app:exact}.

\appendix
\section{Upper bounds on the first plateau}\label{app:upper}

\subsection{Counting signed types}
Call a formula in the names positive if all box names occur positively
and all diamond names negatively. Call it negative for the reverse
signs. A signed type records the truth values of all formulas of
both sorts. The count below uses the fact that $U_i^k$ is equivalent
to a positive formula and $V_j^k$ to a negative one.

To see this, put $T=K_k\to A_i^Y$ and $T'=K_k\land B_j^Y$.
In $K_k$ the only $X$-letters are modal names. By \eqref{eq:edge}
the box names occur negatively and the diamond names positively.
Thus $T$ reverses these signs and $T'$ preserves them. Apply
Lyndon interpolation for $\IPL$~\cite{Kurahashi} to the two
entailments given by \eqref{eq:adj}, obtaining
\[
 U_i^k\ip I,\qquad I\ip T,\qquad
 T'\ip J,\qquad J\ip V_j^k .
\]
Each letter in an interpolant must occur with the same sign on
both sides of the corresponding entailment. Hence $I$ and $J$ use
only $X$-names, with $I$ positive and $J$ negative. Since neither
contains a $Y$-letter, \eqref{eq:adj} gives $I\ip U_i^k$ and
$V_j^k\ip J$, as required.

\begin{proposition}\label{prop:types}
Let $m$ be the number of names. Suppose that amongst all finite IPL
models satisfying $E_k$ everywhere, the points forcing a name $c$
realise at most $N_c$ signed types, for every $c$. Then
\[
 h(\mathcal S)\le k+\sum_i 2^{m-1+N_{b_i}}+\sum_j N_{d_j}.
\]
For at most two names, $h(\mathcal S)\le
10\,|\{b_i\}|+4\,|\{d_j\}|\le20$ with arbitrary matrices.
\end{proposition}
\begin{proof}
For each strict step from $E_r$ to $E_{r+1}$ with $r\ge k$, use
the finite model property of IPL to obtain a finite rooted poset
forcing $E_r$ and locally violating a new clause. For a box move to
a maximal point still missing $b_i$ while retaining $U_i^r$. All
strict futures force $b_i$. The other current bits and the set of
strict-future signed types determine all signed formulas here by
induction, including the local case of implication. For a diamond
the point already forces $d_j$ and its type suffices. A record
tagged by its head can never occur at a later strict step. For
example the old $U_i^r$ is positive up to equivalence and would
be true at the new point, where $b_i$ is again missing. This
violates the clause already imposed by $E_{r+1}$. The negative
formula for $V_j^r$ gives the same contradiction for a diamond.
There are at most $2^{m-1}$ choices for the other bits at a box
failure and $2^{N_{b_i}}$ choices for its set of strict-future
types. This gives the sum.

For $m\le2$, on any cone forcing one name substitute $\top$ for
it. For the remaining box variable $x$ the positive and negative
formulas reduce, respectively, to
\[
             \bot,x,\neg\neg x,\top \qquad\text{and}\qquad
             \bot,\neg x,\top .
\]
For a diamond interchange the lists. Each list is a chain and the
IPL negation identities give closure under implications with domain
from the opposite list. There are four types, according as $x$,
$\neg x$, $\neg\neg x$ without $x$, or neither negation holds.
Denote them $T,Z,N,U$. At a maximal box failure with $x$ true,
the set of strict-future types is empty or $\{T\}$. With $x$ false
there are at most eight possibilities, since $N$ in this set requires
$T$ and $U$ requires both $T,Z$ by finiteness. Thus ten records
per box and four per diamond suffice. A missing variable can be
padded by a constant.
\end{proof}

Order tuples of names by adding boxes and removing diamonds. More
precisely, let $X\sqsubseteq Y$ abbreviate the conjunction of all
$b_i^X\to b_i^Y$ and $d_j^Y\to d_j^X$. Use $X\simeq Y$ for agreement
in both directions. For Boolean vectors this denotes the induced
order, as distinct from intuitionistic extension of a point.

\begin{corollary}\label{cor:terminal}
Fix $k$. For each name $c$, suppose that in every finite cone forcing
$E_k\land c$ there is a terminal point whose vector is above every
vector of the cone under $\sqsubseteq$. The direction may instead be
below for every such cone, separately for each $c$. In
Proposition~\ref{prop:types} one can use $N_c=C_q$ where
\[
       q=2^m,\qquad C_0=0,\qquad C_{a+1}=2^m q\,2^{C_a}.
\]
This gives a primitive recursive bound in $m,k$.
\end{corollary}
\begin{proof}
In the upper direction the negative theory of the root equals that
of the indicated terminal point. One implication is persistence.
For the other set all bits constantly to that terminal vector on
the cone. Returning to the original valuation can only enlarge
the truth sets of negative formulas by their signs. Applying the
hypothesis to each subcone gives at most $q$ negative theories,
ordered by inclusion along intuitionistic extension.

Record current bits, the negative theory and the set of records
at futures with strictly larger negative theory. There are at most
$q$ recursive levels. These records determine positive formulas.
For a positive implication whose negative antecedent holds here,
test its consequent here by persistence. Otherwise only futures
with a strictly larger negative theory can refute the implication.
Induction proves the assertion, and the recurrence counts the
records. Interchange signs in the lower direction.
\end{proof}

\subsection{Changing a target tuple}
We next give a different sufficient condition which depends on
the actual matrices. In this subsection $X,Y$ denote just tuples of
modal names and $u$ denotes the ordinary target letters. Write
$R_0(X,Y,u)$ for \eqref{eq:edge}, with $A_i(Y,u),B_j(Y,u)$ the
atomised matrices. Define
\[
 L_i(X,Y)=\forall u\,(R_0\to A_i(Y,u)),\qquad
 M_j(X,Y)=\exists u\,(R_0\land B_j(Y,u)).
\]
The adjunctions give $U_i^a=\forall Y(E_a(Y)\to L_i(X,Y))$ and
$V_j^a=\exists Y(E_a(Y)\land M_j(X,Y))$. Also
\begin{equation}\label{eq:mixed}
 X\sqsubseteq Y\ip U_i^a(X)\to U_i^a(Y),\qquad
 X\sqsubseteq Y\ip V_j^a(Y)\to V_j^a(X),
\end{equation}
since any edge from $Y$ can be used from $X$. We specify how
parameters are handled in these equations. Let $x$ belong to a
model $M$ for the retained letters. Then $x\V\forall u\,C$
exactly when for every bounded order map $p:N\to M$, every $y$
with $p(y)\ge x$ and every valuation of $u$ on $N$, we have
$y\V C$ with the retained letters pulled back along $p$.
Dually $x\V\exists u\,C$ exactly when there exist such $p,y$
and a valuation with $p(y)=x$ and $y\V C$. These assertions follow from
the witness construction in Section~\ref{sec:rounds} and the two
implications of \eqref{eq:adj} obtained by taking the interpolant
itself for $C$. All retained formulas pull back along a bounded
map. Hence these tests commute with substitution in retained
parameters when the substituted formulas avoid the eliminated
letters. The tests for $L_i,M_j$ first eliminate the ordinary
letters, so composing the bounded maps verifies the two successive
eliminations above. In particular a witnessing valuation need
not live on the original preorder.

Partition the names into $D\ge1$ ordered nonempty groups, and let $S_a$
be the first $a$ groups together. Write $Y=_{S_a}Y'$ for agreement
there. Let $\lambda$ be inherited under $\sqsubseteq$, and let $\chi$
be any IPL formula of the names. The following \emph{lifting condition}
at $\ell$ is a finite list of IPL entailments. For $0\le a<D$, assume
\begin{equation}\label{eq:hyp}
\begin{gathered}
 \lambda(X),\ E_\ell(X),\ E_\ell(Y),\ E_\ell(Y'),\
 X\sqsubseteq Y,\ Y\sqsubseteq Y',\\
 \chi(Y)\to(Y\simeq Y'),\qquad Y=_{S_a}Y'.
\end{gathered}
\end{equation}
Under these assumptions require
\begin{align}
 L_i(X,Y')&\to L_i(X,Y) &&(b_i\in S_{a+1}),\nonumber\\
 M_j(X,Y)&\to M_j(X,Y') &&(d_j\in S_{a+1}).
                                                  \label{eq:lift}
\end{align}

\begin{lemma}\label{lem:restore}
Suppose \eqref{eq:lift} holds under \eqref{eq:hyp}. Let $k\ge\ell$,
$s=k+D$. If $E_k,\lambda,\chi\ip E_s$, then
$E_s,\lambda\ip E_{s+1}$.
\end{lemma}
\begin{proof}
For $0\le a<D$ construct tuples $F_a$ of formulas such that under
$E_{k+a}(X),\lambda(X)$ the tuple $X'=F_a(X)$ satisfies
\begin{equation}\label{eq:restore}
 X\sqsubseteq X',\qquad \chi(X)\to(X\simeq X'),\qquad
 E_s(X'),\qquad X=_{S_a}X'.
\end{equation}
Set $F_0(X)_{b_i}=\chi(X)\to b_i^X$ and
$F_0(X)_{d_j}=\chi(X)\land d_j^X$. To verify a box clause in
$E_s(F_0(X))$, assume $\chi(X)$ when proving its head. The tuples
then agree and the hypothesis supplies $E_s(X)$. In a diamond clause
the antecedent already supplies $\chi(X)$. This proves the base.

Given $F_a$, put $Y'=F_a(Y)$, and use fresh ordinary letters $u'$.
Define
\begin{align*}
 J&=(X\sqsubseteq Y)\land E_{k+a}(Y),&
 W&=J\land R_0(X,Y',u'),\\
 I_i&=\forall Y,u'\big(W\to(A_i(Y',u')\land b_i^{Y'})\big),\\
 N_j&=\exists Y,u'\big(W\land(B_j(Y',u')\lor d_j^{Y'})\big).
\end{align*}
Here superscripts on a name select a component of a formula tuple.
When $a+1<D$ set
\[
 F_{a+1}(X)_{b_i}=F_0(X)_{b_i}\land I_i,\qquad
 F_{a+1}(X)_{d_j}=F_0(X)_{d_j}\lor N_j .
\]
Work under $\Gamma=E_{k+a+1}(X),\lambda(X)$. With $J$ we have
$\lambda(Y)$, so \eqref{eq:restore} applies at $Y$ and we have all
of \eqref{eq:hyp}. By the edge in $W$, $b_i^X$ implies $I_i$
and $N_j$ implies $d_j^X$. Thus the new tuple lies between $X$
and $F_0(X)$, giving order and agreement under $\chi$.

For $a+1<D$ and a box in $S_{a+1}$ suppose $I_i$ and the old edge
$R_0(X,Y,u)\land E_{k+a}(Y)$. This gives $J$, whence $I_i$
yields $L_i(X,Y')$. By \eqref{eq:lift} obtain $L_i(X,Y)$ and
therefore $A_i(Y,u)$. Eliminating $Y,u$ gives $U_i^{k+a}(X)$
and hence $b_i^X$. For a diamond in $S_{a+1}$, the old edge and
$B_j(Y,u)$ give $J,M_j(X,Y)$, hence $M_j(X,Y')$. Together with
$J$ this yields $N_j$ by \eqref{eq:adj}. Hence $V_j^{k+a}(X)$
implies $N_j$, so under $\Gamma$ also $d_j^X$ implies $N_j$.
This proves agreement on the enlarged set.

Write $X'=F_{a+1}(X)$. The adjunctions give
$W\ip R_0(X',Y',u')$, and $\Gamma,W\ip E_s(Y')$.
For $b<s$ the assumption $U_i^b(X')$ now gives $A_i(Y',u')$ and,
by \eqref{eq:mixed}, $U_i^b(Y')$, hence $b_i^{Y'}$. Discharge
$W$ and quantify to obtain $I_i$. The conjunct $F_0(X)_{b_i}$
follows by assuming $\chi(X)$ as in the base. Dually $B_j(Y',u')$
gives $V_j^b(X')$ under $W$, and $d_j^{Y'}$ gives $V_j^b(Y')$,
hence $V_j^b(X')$. Eliminate the witness for $N_j$ and handle
$F_0(X)_{d_j}$ as in the base. This proves $E_s(X')$.

At $a=D-1$ we have $\Gamma=E_s(X),\lambda(X)$ and
$J=(X\sqsubseteq Y)\land E_{s-1}(Y)$. Without building a further
tuple, use $E_s(Y')$ and \eqref{eq:lift} for every head. Under
$\Gamma,J$ this gives the chains
\[
 U_i^s(X)\ \vdash\ L_i(X,Y')\ \vdash\ L_i(X,Y),\qquad
 M_j(X,Y)\ \vdash\ M_j(X,Y')\ \vdash\ V_j^s(X).
\]
Every old edge forces $X\sqsubseteq Y$. Using $K_{s-1}$ and
eliminating its target variables gives $U_i^s\to U_i^{s-1}$
and $V_j^{s-1}\to V_j^s$ under $\Gamma$. The clauses of $E_s$
now give all those of $E_{s+1}$.
\end{proof}

\begin{theorem}\label{th:plateau}
Let $m\ge1$. Suppose the lifting condition holds at $\ell$ with
$\lambda=\top$ and $\chi(X)=\bigwedge_c(c^X\lor\neg c^X)$.
Then $h(\mathcal S)\le\ell+mD$. With $\chi=\bot$ instead, the bound
is $\ell+D$.
\end{theorem}
\begin{proof}
The second statement follows immediately from Lemma~\ref{lem:restore}.
For the first, at a point $x$ let $v$ be the constant Boolean
vector whose true box names are exactly those true at $x$ and
whose true diamond names are those true somewhere above $x$.
Thus $v\sqsubseteq X$ on the cone. Put
\[
 \lambda_v(X)=\bigwedge_{v(b_i)=1} b_i^X\land
              \bigwedge_{v(d_j)=0}\neg d_j^X .
\]
This holds at $x$ and is inherited under $\sqsubseteq$.
Write $q(x)$ for the number of false boxes and true diamonds of
$v$. If $x\V E_s$, then the constant vector $v$ satisfies $E_s$.
Indeed a violated box clause there would give its antecedent at
$x$ by \eqref{eq:mixed}, with its head missing. A violated diamond
clause would make its consequent false throughout the cone even
though the diamond holds somewhere. The value of an IPL formula
under a constant assignment is independent of the preorder, so
this calculation uses the Boolean valuation \emph{after}
interpolation.

We prove by induction on $n$ that for $q(x)\le n$ and
$s\ge\ell+nD$, forcing $E_s$ at $x$ implies forcing $E_{s+1}$.
For $n=0$ every box holds and every diamond is false throughout
the cone, so all clauses hold. For the step from $n$ to $n+1$
write $s=k+D$. We have $k\ge\ell+nD$. The lifting condition
with $\lambda=\top$ remains available with the extra hypothesis
$\lambda_v$. To apply Lemma~\ref{lem:restore} it suffices to show
$E_k,\lambda_v,\chi\ip E_s$. At any point $z$ satisfying these
premises all names are constant above $z$, with vector
$w\sqsupseteq v$. If $w=v$ use the calculation for $E_s$ above.
Otherwise $q(z)<q(x)$, and applying the induction hypothesis
at $z$ successively from $k$ through $s-1$ yields $E_s$.
This proves the induction step. Take $n=m$.
\end{proof}

\begin{corollary}\label{cor:stable}
Let $D$ be the maximum modal depth in a nonempty stock.
If each atomised box matrix is increasing in $\sqsubseteq$ or
IPL-stable, and each atomised diamond matrix is decreasing or
IPL-stable, then $h(\mathcal S)\le mD\le m^2$. If all have the
indicated monotonicities, $h(\mathcal S)\le D$. For at most three
boxes and no diamonds, with arbitrary matrices, $h(\mathcal S)\le
20+D\le23$.
\end{corollary}
\begin{proof}
Group the names by modal depth. Increasing means
$Y\sqsubseteq Y'\ip C(Y,u)\to C(Y',u)$, decreasing reverses this
implication, and stable means $\neg\neg C\ip C$.
Under \eqref{eq:hyp}, matrices of heads in $S_{a+1}$ agree for
fixed $u$, since only earlier groups occur. Thus it suffices for
\eqref{eq:lift} that $R_0(X,Y,u)$ imply $R_0(X,Y',u)$. For monotone
matrices this follows directly with $\chi=\bot$. With the decidability
formula $\chi$ in Theorem~\ref{th:plateau}, IPL proves $\neg\neg\chi$.
Consequently corresponding matrices have equivalent double negations.
This suffices for stable matrices. Apply the theorem with $\ell=0$.

For boxes alone take $\chi=\bigvee_i b_i$. Each source box
true at a future implies $\chi(Y)$ there under the old edge.
The two target tuples thus agree wherever a box imposes an
obligation. This proves transfer of the edge, hence the lifting
condition with arbitrary matrices. We show for every fixed
box name $b$ among at most three that $E_{20},b\ip E_s$ for
every $s$. This is precisely the remaining hypothesis of
Lemma~\ref{lem:restore} for $k=20$ and $\lambda=\top$.

First there is an $r\le20$ with $E_r,b\ip E_{r+1}$. Otherwise
there are 21 strict steps witnessed on cones forcing $b$.
The head selected at each maximal failure must be one of the
other two box names. Replacing $b$ by $\top$ preserves
every signed formula on the cone, so the ten records per head
from Proposition~\ref{prop:types} still distinguish these steps.
There are only twenty records.

This local equality persists. Induct on $s$ to show
$E_r,b\ip E_s$. In the successor step it suffices under $E_r,b$
to derive $U_i^r$ from $U_i^s$ for every $i$, since the local
equality provides $U_i^r\to b_i$. Any edge with target satisfying
$E_r$ passes the true name $b$ to that target. The induction
hypothesis gives $E_s$ there, so $U_i^s$ supplies the required
matrix. Universal elimination and introduction are justified by
the bounded-map tests above. This proves persistence without
changing the stock. Finally $E_{20}$ entails $E_r$, as required.
In both numerical bounds $D\le m$ because a formula of depth $D$
contains a chain of $D$ distinct modal subformulas.
\end{proof}

\section{An exponential delay with few modal subformulas}\label{app:few}

\begin{theorem}\label{th:few}
For every $n\ge1$ there are $\IKF$-valid formulas of depth two
and length $O(n)$ symbols whose first successful round for their
own stock is exactly $2^n$. One may impose any one of the following
restrictions.
\begin{enumerate}
\item Neither disjunction nor diamond occurs.
\item There are exactly six distinct modal subformulas, all boxes.
\item There are exactly five distinct modal subformulas, four boxes
and one diamond.
\end{enumerate}
\end{theorem}

\subsection{The history argument}
Let $W=\{0,1\}^n$ and $N=2^n$. The key observation is that the
iteration can remember a set of previously selected words. A single
box will carry the information forward. Its matrix uses $2n$
ordinary output letters $a_i^e$, for $1\le i\le n$ and $e=0,1$.
A conjunction $G$ of gate definitions specifies these letters as
tests of negative sign in the sense of Appendix~\ref{app:upper}.
The only modal inputs to the gates are boxes or diamonds of atoms.
Consequently if $G$ holds at both ends of \eqref{eq:edge}, the
outputs transfer from target to source. Indeed, after unfolding
the gates, positive tests transfer forwards and negative tests
backwards, by simultaneous induction. Implication reverses the
sign in its antecedent.

Let $s_i^0=\neg s_i$, $s_i^1=s_i$. In case~(i) put $f=\bot$ and
in the other two cases take $f$ fresh. Define
\begin{align*}
 D_\sigma&=\bigwedge_i a_i^{\sigma_i},&
 A&=\bigwedge_{i,e}(s_i^e\to a_i^e),& C&=A\to f,\\
 J_i&=(s_i\to t)\to((\neg s_i\to t)\to t).
\end{align*}
The formula is
\[
 H=G\land\bigwedge_i J_i\land(A\to\bx C)\land(C\to t)
                                     \land(\bx t\to t),\qquad
 F_n=(H\land\bx H)\to t .
\]
In IPL arguments modal expressions stand for their names.
For $\sigma\in W$ let $P_\sigma=D_\sigma\to(\bx C\land C)$.
For $T\subseteq W$ and $r+|T|\ge N$ we claim
\begin{equation}\label{eq:history}
     E_r,H,\bx H,\{P_\sigma:\sigma\in T\}\ip t.
\end{equation}

Induct on $r$. If a point satisfying the hypotheses misses $t$,
then for every $i$ there is an extension still missing $t$ which
forces $s_i$ or $\neg s_i$. Otherwise both $s_i\to t$ and
$\neg s_i\to t$ hold, contradicting $J_i$. Iteration gives a
point still missing $t$ with a complete pattern $\tau$. Throughout
its cone $A$ is equivalent to $D_\tau$. If $\tau\in T$, then
$P_\tau$ gives $A\to C$, hence $C$ by contraction and therefore $t$.
This also settles the base case, since $T=W$ when $r=0$.

Suppose $\tau\notin T$ and $r>0$. At the point with this pattern,
the name $\bx t$ is missing, so $U_t^{r-1}$ fails by
\eqref{eq:round}. By \eqref{eq:adj} there is a joint IPL valuation
satisfying the source hypotheses and pattern, the edge formula,
and $E_{r-1}(Y)$, with $t^Y$ false. Indeed, entailment of
$K_{r-1}\to t^Y$ from the source hypotheses and pattern would
give $U_t^{r-1}$. The target has $H$ and $\bx H$ by the source
$\bx H$. To verify $P_\sigma$ at the target, take any extension
forcing $D_\sigma$ there. Transfer it backwards through the gates.
For $\sigma\in T$ use the old $P_\sigma$, and for $\sigma=\tau$
use $A\to\bx C$, to get $\bx C$ at the source. The edge gives
both $\bx C$ and $C$ at the target. Thus the induction hypothesis
with $T\cup\{\tau\}$ contradicts the failure of $t^Y$.
Taking $T=\varnothing$ proves success at $N$.

\subsection{The address models}
For failure at earlier rounds we need a rooted IPL poset whose
root $o$ has incomparable immediate successors $w_\alpha$ for
$\alpha\in W$, with any remaining points strictly above at least
one such successor. The input names have the same valuations as
their atomic operands. Require $a_i^e$ to fail at $o$ and to hold
at $w_\alpha$ exactly when $\alpha_i=e$. In case~(i) we use no
points above the addresses.

For each nonempty history of distinct words, write $T$ for the
set used and $\tau$ for its last word. On the common poset make
$s_i$ constantly $\tau_i$ and put $f$ precisely at points strictly
above the addresses. Put $t$ and the name $\bx t$ everywhere except
at $o$, the name $\bx H$ everywhere, and $\bx C$ on the truth set
of $f$ together with the addresses in $T$. Interpret the gate
letters by their definitions. Among the addresses $A$ holds just
at $w_\tau$. Thus $C$ fails precisely at $w_\tau$ and $o$.
Each $J_i$ holds because $s_i$ is decided. The remaining conjuncts
of $H$ hold by the assignments, so $F_n^\#$ fails at $o$.

Appending an unused word gives a target valuation on the same
poset. The edge formula holds everywhere since all previously
used addresses now satisfy $C$ and retain $\bx C$, and the input
valuations are unchanged. Any such extension witnesses a missing
$\bx t$ or missing input box, and supplies the operand of a true
input diamond. For a missing $\bx C$ at $w_\alpha$ append $\alpha$,
and at $o$ append any unused word. By induction on $r$, all histories
of length at most $N-r$ satisfy $E_r$ everywhere. In the step to
$r+1$ both the original history and every extension by one unused
word satisfy $E_r$. At a missing box the corresponding extension
rules out $U_i^r$ by \eqref{eq:adj}, and at a true diamond it gives
$V_j^r$. These arguments apply at every future, as required for
the implications in \eqref{eq:round}. A one-word history now
witnesses failure at every $r<N$.

In (i) use a star and set
\[
               G=\bigwedge_{i,e}(a_i^e\leftrightarrow\neg\bx p_i^e).
\]
Give $p_i^e$ and its box name truth just at leaves with
$\alpha_i\ne e$. The tests have the stated values. Each
equivalence abbreviates two implications, as required.

\subsection{A constant number of gates per bit}
For (ii) and (iii) we construct one row for each bit. Each row
has four points used in building the next row, called controls,
and two points used to read the current bit, called signals.
The distinction is essential because the signals of one row must
remain inaccessible from all later rows.

We first describe the finite top of the poset. Start with three
points $u_0,u_1,u_2$. For both signs $s\in\{+,-\}$ construct
tests $q_i^s$ which isolate $u_i$ among these points, and
$\rho^s$ which holds just at their strict futures.

In (ii) take the $u_i$ maximal. Give $x_i=\bx p_i$ and $p_i$
truth only at $u_i$. Put
\[
 \rho^s=\bot,\qquad q_i^+=x_i,\qquad
 q_i^-=\bigwedge_{j\ne i}\neg x_j .
\]
In (iii) put $p=\bx u$ and $q=\di v$. Take maxima $a,b$ and
points $c,d,e$ whose only strict future is $b$. Give $(p,q)$
the values $00,11,00,10,01$ at $a,b,c,d,e$ respectively and
$00$ elsewhere. Give $u,v$ the values of $p,q$. The strict
futures of $u_0,u_1,u_2$ are respectively $\{a,b\}$,
$\{a,b,c\}$ and $\{a,b,d,e\}$. Define
\begin{align*}
 \rho^+&=\neg q\lor\neg\neg p,&
 q_0^+&=\neg\neg q\to p,\\
 q_1^+&=(\neg\neg p\to q)\to(p\lor\neg q),&
 q_2^+&=(p\to q)\to \rho^+ .
\end{align*}
Swap $p,q$ for the negative tests. On this eight-point poset
both $\rho$ tests hold exactly at $a,b,c,d,e$. The three positive
tests hold on $\{a,b,d,u_0\}$, $\{a,b,c,d,u_1\}$ and
$\{a,b,c,d,e,u_2\}$ respectively, by evaluation on the listed
cones. For negative tests interchange $d,e$.

Introduce four controls in row zero. Their immediate futures are
the subsets $S_j=\{0,1,2\}\setminus\{j\}$ of the three points, for
$j=0,1,2,3$, using indices to denote points. Thus $S_3$ is the
whole triple. Put
\begin{align*}
 R_0^s&=\rho^s\lor\bigvee_{i<3}q_i^s,&
 h_i^s&=q_i^{-s}\to\rho^s,\\
 g_{0,j}^s&=\bigwedge_{i\notin S_j}h_i^s
       \land\bigwedge_{i\in S_j}(h_i^{-s}\to R_0^s).
\end{align*}
Here the index $i$ ranges over $0,1,2$. On a control $R_0^s$
fails and holds at every strict future. Indeed, the control sees
at least two different $u_i$, so persistence excludes all $q_i^s$
there. The test $h_i^s$ holds exactly when $u_i$ is inaccessible.
The last implication therefore tests accessibility. This proves
that $g_{0,j}^s$ selects exactly control $j$ on row zero.
Set $g_{0,4}^s=g_{0,5}^s=g_{0,3}^s$.

For $1\le k\le n$, index the six points of row $k$ by
$j=0,\dots,5$, corresponding in order to the pairs
\[
                  (P_0,P_1,P_2,P_3,P_4,P_5)=(01,02,03,12,13,23).
\]
Point $j$ has as its immediate futures the two controls in $P_j$
of row $k-1$. Points $0,\dots,3$ are the new controls and
points $4,5$ are signals. Use
\begin{align*}
 R_k^s&=R_{k-1}^s\lor\bigvee_{i<6}g_{k-1,i}^s,\\
 g_{k,j}^s&=\bigwedge_{i\in\{0,1,2,3\}\setminus P_j}
                      (g_{k-1,i}^{-s}\to R_{k-1}^s).
\end{align*}
Inductively $R_k^s$ fails on row $k$ and holds at every strict
future of a point in that row. In fact, none of the preceding
selectors can hold on two distinct controls, and each control
has its selector. The displayed implication at point $j'$ tests
that the control $i$ is outside $P_{j'}$. This uses the induction
hypothesis about strict futures and the failure of the antecedent
at $j'$ itself. The pairs all have size two, so $g_{k,j}^s$
holds on the row exactly at $j$.

Place $w_\alpha$ below signal $4+(1-\alpha_k)$ of every row
$1\le k\le n$. Put $o$ below all addresses and take the order
generated by these prescriptions. Set
\[
              a_k^e\ \leftrightarrow\ (g_{k,4+e}^+\to R_k^-).
\]
When $\alpha_k\ne e$, the indicated signal witnesses failure.
When $\alpha_k=e$, the antecedent fails at $w_\alpha$ by
persistence to the other signal. Earlier rows satisfy $R_k^-$
by the recurrence. Every path from a later signal up to row $k$
meets a control there. Below or at that control the antecedent
fails by persistence, and strictly above it the consequent holds.
Thus the equivalence gives the required output at each address.
Each output fails at $o$ since it fails at some address. Restrict
now to the upward cone of $o$, discarding any unused controls.
This leaves all IPL values in that cone unchanged and gives
precisely the required rooted poset.

Use fresh ordinary letters for $R_k^s,g_{k,j}^s$ and include their
defining equivalences and the output equivalences in $G$. Within
row zero expand the fixed finite tests. All output expressions have
negative sign after unfolding. Only a constant number of symbols
is added per row, even in tree syntax, because each recurrence
refers to the preceding gate letters. Apart from the input names
the modal subformulas are exactly $\bx C,\bx t,\bx H$. In
particular $C$ is propositional and $\bx H$ has depth two.
The three constructions have size $O(n)$ in symbols and
$O(n\log(n+1))$ in bits. This proves Theorem~\ref{th:few}.\qed

In particular no function of the number of distinct modal subformulas
and the modal depth alone bounds the first successful round.

\section{An exact doubly exponential round count}\label{app:exact}

\begin{theorem}\label{th:exact}
For every $n\ge1$ there is an $\IKF$-valid formula $\Psi_n$ of
depth two with $O(n)$ symbols and $O(n)$ distinct modal
subformulas such that, for its own stock,
\[
                  r_{\mathcal S}(\Psi_n)=2^{2^n}+n-1 .
\]
\end{theorem}

Put $L=2^n$ and $N=2^L$. A machine step describes two consecutive
$L$-bit numbers. Their $L$ positions have $n$-bit addresses.
An address check needs $n$ modal edges. With $n+k$ levels
available we can check $k+1$ successive increments, including
the increment at the starting point. The lower bound will show
that the extra $n$ levels really are needed.

\subsection{The formula}
Use the letters $\Sigma=\{00,01,10,11\}$, with $b_1,b_2$ denoting
the old and new bit of $b\in\Sigma$. Both numbers and addresses
are read least significant bit first. Let
\[
 J=\bigl(\{10\}\times\{10,01\}\bigr)
     \cup\bigl((\Sigma\setminus\{10\})\times\{00,11\}\bigr).
\]
A nonempty sequence encodes a nonwrapping increment if and only
if it starts in $\{10,01\}$, its adjacent pairs belong to $J$,
and its last letter differs from $10$. Indeed, a carry enters
the first position and is propagated exactly at $10$. The word
therefore consists of a possibly empty run of $10$, one $01$,
and unchanged bits.

Set $\Psi_n=(M\land G\land\bx G)\to t$. We specify the conjunction
$G$. A requirement $D$ under $C$ means the conjunct $C\to D$.
Use all instances over $h,v\in\{0,1\}$ and the displayed index
ranges. Positions within an address are numbered from $1$ to $n$.

\smallskip\noindent
\emph{Transitions.}
$M$ marks a machine point, $A$ activation, $t$ escape, and
$H_0,H_1$ the phases. Write $W=(A\to t)\to t$.
Under $M$ require $H_0\lor H_1$, $(H_0\land H_1)\to t$ and $W$.
Under $M\land A$ require
\begin{equation}\label{eq:machine}
 \di(M\land W),\qquad \di(M\land t)\to t,\qquad
 H_h\land\di(M\land H_h)\to t .
\end{equation}

\smallskip\noindent
\emph{Addresses and samples.}
Use flags $m_i^v$ for a sampled address and $g_i^v$ for a chosen
address. Require $p\to\bx p$ for each such flag and for the
complete-sample flag $m_f$. Forbid opposite values of the same
bit by an implication to $\bot$. Flags $z_I,z_O$ disable the
incoming and outgoing tests respectively. Use fresh $L_j,f_j$
where not defined by $L_0=A$, $f_0=t$, $f_n=z_O$.
Under $M$ require $L_n\to m_f$ and
\begin{equation}\label{eq:ma}
 L_j\to\big(((L_{j+1}\land m_{j+1}^v)\to f_{j+1})\to f_j\big)
                         \qquad(0\le j<n).
\end{equation}
Under $M\land m_f$ require $\bigvee_{b\in\Sigma}V_b$ and
$V_b\land V_c\to(z_I\land z_O)$ for $b\ne c$.
Under $M\land A\land m_f$ require
\begin{equation}\label{eq:passing}
 \di(M\land z_I)\to z_O,\qquad
 V_b\land\di(M\land V_c)\to z_O\quad(b_2\ne c_1).
\end{equation}

\smallskip\noindent
\emph{Address selection.}
Write $Q_{h,j,v}=\di(D_j^h\land g_j^v)$ for fresh tags $D_j^h$.
Include
\begin{align}
 M\land H_h&\to(t\lor(Q_{h,1,0}\land Q_{h,1,1})),\nonumber\\
 D_j^h&\to Q_{h,j+1,0}\land Q_{h,j+1,1}
                                   &&(1\le j<n).\label{eq:gpath}
\end{align}
Under $D_n^h$ require $\bigvee_{(b,c)\in J}R_{b,c}$.
Under the additional guard $\bigwedge_i g_i^0$ require that
disjunction restricted to $b\in\{10,01\}$, and under
$\bigwedge_i g_i^1$ require it restricted to $b\ne10$.
The selected pair need not be unique.

\smallskip\noindent
\emph{Readout.}
Let $T_i(b)=g_i^{b_1}\land m_i^{b_2}$ and set
\[
 X_i=T_i(10)\lor T_i(01),\qquad
 Y_i=T_i(00)\lor T_i(11),\qquad
 Z_i=\bigvee_{b\ne10}T_i(b).
\]
Define
\begin{align*}
 \eqtest&=\bigwedge_i Y_i,\\
 \nexttest&= X_1\land Z_n\land\bigwedge_{1\le i<n}
 \big((T_i(10)\land X_{i+1})\lor(Z_i\land Y_{i+1})\big).
\end{align*}
These tests express $m=g$ and $m=g+1$ without wrap. Each requires
all $g$ and $m$ bits. For $u\in\{I,O\}$ and $(b,c)\in J$, under
$M\land H_h\land m_f$ require
\begin{align}
 \di(D_n^h\land R_{b,c}\land\eqtest)&\to(z_u\lor V_b),\nonumber\\
 \di(D_n^h\land R_{b,c}\land\nexttest)&\to(z_u\lor V_c).
                                                     \label{eq:readout}
\end{align}
This completes $G$. Its modal operands are propositional. Each
long comparison occurs a constant number of times, so the length
is $O(n)$ symbols and $O(n\log(n+1))$ bits.

\subsection{Why round \texorpdfstring{$N+n-1$}{N+n-1} succeeds}
Suppose it fails. By Theorem~\ref{th:unroll} take a layered
witness and a top-layer point satisfying $M,G^\#$ and the name
of $\bx G$ but missing $t$. Read modal expressions as names.
Along any edge out of a positive layer the clauses of
\eqref{eq:edge} carry $G^\#$ and the name of $\bx G$ forwards.
They pass a diamond name backwards whenever either the operand
or that name holds at the target. Thus, along a nonempty path,
flags travel forwards and an operand at the end yields its
diamond name at the start. The same holds after lifting the
path from any intuitionistic extension of its starting point
by successive applications of \eqref{F}.

\begin{lemma}\label{lem:increment}
At a machine point $y$ as above with at least $n$ levels left,
the samples in its cone which force $m_f$, specify all address
bits and miss at least one of $z_I,z_O$ agree at each address
on the unique letter of a single nonwrapping increment.
Moreover, there is a common activation $x\ge y$ missing $t$
above which every address has such a sample missing $z_O$.
\end{lemma}
\begin{proof}
Fix the phase $h$ at $y$. For each address $\alpha$ follow the
$n$ witnessed diamonds in \eqref{eq:gpath} choosing its $g$ bits.
Each chosen bit passes to the next point. At the end choose an
allowed pair $(b_\alpha,c_\alpha)\in J$ respecting the applicable
endpoint condition. This is possible even at level zero, since
$G^\#$ passes there.

From any of the stated samples at $\alpha$, lift this entire path.
The $m$ flags pass along the path. The selected tag, pair and $g$
bits persist at the new endpoint. Thus the equality operand of
\eqref{eq:readout} holds there. Pass its diamond name back to
the sample. The missing escape flag forces $V_{b_\alpha}$ and
precludes any other letter. For a sample at $\alpha+1$ in range
use $\nexttest$ to obtain $V_{c_\alpha}$.

Since $W$ holds and $t$ fails, some $x\ge y$ forces $A$ and
misses $t$. From this same $x$ use \eqref{eq:ma} for each desired
address. At stage $j$ the presence of $L_j$ and absence of $f_j$
give an extension with $L_{j+1}$ and the requested bit but
without $f_{j+1}$. At the end $m_f$ holds and $z_O$ fails.
Every address is therefore represented and uniqueness gives
$c_\alpha=b_{\alpha+1}$ at each nonfinal position. The endpoints
and $J$ give a nonwrapping increment.
\end{proof}

At $x$ take the edge of \eqref{eq:machine} to a point $y'$ with
$M,W$. Its phase is opposite and $t$ fails there by the other
transition clauses. Lift this edge by \eqref{F} from each outgoing
sample above $x$. The resulting samples above $y'$ carry the
same addresses and $m_f$. By \eqref{eq:passing}, $z_I$ fails there
and the new first bit equals the old second bit. Whenever $y'$
still has at least $n$ levels left, its increment therefore starts
at the preceding result. If the starting increment is $j\mapsto j+1$
and there are $n+k$ levels left, induction on $k$ now gives
$j+k+1<N$. Taking $k=N-1$ is impossible.

\subsection{Witnesses at a shorter budget}
For the converse we use the following consequence of unrolling.
\begin{lemma}[Budgets]\label{lem:budget}
Give a preorder persistent valuations of ordinary letters and
names and a budget $b(x)\in\mathbb N\cup\{\infty\}$ constant
on comparable points. Suppose a relation satisfies the pointwise
conditions \eqref{eq:edge}. Retain an edge $xRy$ if
$b(x)>0$ and $b(y)\ge b(x)-1$, with $\infty-1=\infty$.
Suppose the retained edges have both lifts. At positive budgets
require a retained witness for each true diamond name and a
retained edge out of a future refuting the operand of each
missing box name. Then every point of budget at least $r$ forces
$E_r$.
\end{lemma}
\begin{proof}
With the retained edges, $\delta$ holds throughout the positive
budgets. The pointwise conditions give its universal directions
at every future and the witnesses supply the converse directions.
Induction gives $\Theta_r$ at budget at least $r$. The first
implication used in Theorem~\ref{th:unroll} gives $E_r$ there.
\end{proof}

Set $B=N+n-2$. We specify generating edges, assign the names
using those edges, and prove that the assignments satisfy the
edge conditions even after taking transitive closure. The essential
case occurs when fewer than $n$ levels remain. Some diamond names
then require shortcuts to later indices. Each such shortcut
permanently omits one chosen bit, disabling both readout tests.

\smallskip\noindent
\emph{Machine components.}
For $0\le i\le B$ the component $C_i$ has budget $r=B-i$,
phase $h_i=i\bmod 2$ and stored pair
\[
             (\min(i,N-1),\min(i+1,N-1)).
\]
For $r\ge n$ this is a genuine increment. For $r<n$ both entries
equal $N-1$. Write $\lambda_i(\alpha)\in\Sigma$ for the letter
of the stored pair at address $\alpha$.

A position consists of a mode $I,O,S$ (incoming, outgoing, spent)
and a binary prefix $\sigma$ of length at most $n$. Order the
empty positions by $I_\varnothing<O_\varnothing<S_\varnothing$,
and in each mode extend prefixes, taking the order generated by
these comparisons. Nonempty prefixes cannot change mode under
extension. The valuations are as follows.
\begin{itemize}
\item $M$ and $H_{h_i}$ hold throughout. In mode $S$ both phases
hold. The active modes are $O,S$ and $t$ holds in mode $S$ and at
all nonempty prefixes.
\item Put $z_I$ in modes $O,S$, and $z_O$ in mode $S$ and at
nonempty incoming prefixes. For $1\le j\le n$, $L_j$ holds in
mode $O$ at lengths at least $j$. For $1\le j<n$, $f_j$ holds
in mode $S$ and at lengths strictly greater than $j$ in any mode.
\item The prefix supplies the $m$ bits and $m_f$ holds at length
$n$. At a complete prefix $\alpha$ put $V_{\lambda_i(\alpha)}$.
In mode $S$ put all $V$ letters at every length.
\end{itemize}
All unspecified ordinary letters are false. The valuations persist.

For $i<B$ use the generators of Figure~\ref{fig:machine} to the next machine
component, preserving the prefix, including the empty prefix.
A prime indicates the next component.
\begin{equation}\label{eq:machineedges}
 O_\sigma R I'_\sigma,\qquad
 S_\sigma R I'_\sigma,\qquad S_\sigma R O'_\sigma,\qquad
 S_\sigma R S'_\sigma .
\end{equation}
In every component include $S_\sigma R S_\sigma$ at each spent
position. For a source extension retain the target mode and copy
the extended prefix. For a target extension retain the source
mode whenever possible. A change at the target from $I$ to
$O$ or $S$ can only start at an empty prefix, so an outgoing
source may then move to mode $S$. This proves both lifts.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\foreach \x/\k/\a/\side in {0/0/{i}/left,3/1/{i+1}/right}{
 \node at (\x,3.05) {$C_{\a}$};
 \node at (\x+6,3.05) {$C_{\a}$};
 \foreach \y/\p in {0/I,1.10/O,2.20/S}{
  \node[point,label=\side:{$\p_{\varnothing}$}] (A\p\k) at (\x,\y) {};
  \node[point,label=\side:{$\p_{\sigma}$}] (B\p\k) at (\x+6,\y) {};
 }
 \draw[ord] (AI\k)--(AO\k);\draw[ord] (AO\k)--(AS\k);
}
\foreach \k in {A,B}{
 \draw[rel] (\k O0)--(\k I1);
 \draw[rel] (\k S0)--(\k I1);
 \draw[rel] (\k S0)--(\k O1);
 \draw[rel] (\k S0)--(\k S1);
 \foreach \j in {0,1}{
 \draw[rel] (\k S\j) .. controls +(-.42,.61) and +(.42,.61) .. (\k S\j);
 }
}
\draw[gray] (4.28,-.3)--(4.28,3.3);
\end{tikzpicture}
\caption{Machine generators at the empty prefix (left) and at
a fixed nonempty prefix (right). Solid arrows are intuitionistic
extensions. Dashed arrows are modal edges. Mode $S$ provides a
lift when the target changes mode.}
\label{fig:machine}
\end{figure}

\smallskip\noindent
\emph{Checker components.}
A checker is an ordered copy of the positions, with fixed parameters
\[
          (i,h,j,\gamma,c,d,\epsilon).
\]
Here $i$ is the index of the machine component $C_i$ from which
the checker was entered. It is retained on every subsequent
checker step. The phase $h$ alone would not determine the letters
of the stored pair. We have $1\le j\le c\le n$, the word $\gamma$ has
$n$ bits, $c$ is the cap, and $d$ is either absent or a single
omitted index less than $j$. An omission requires $c=n$.
The marker $\epsilon$ is either genuine or free. A genuine
checker has cap $n$, no omission, and $i<N-1$.
Its component, like every checker component, has budget
$\infty$ when $c=n$ and $c-j$ otherwise. We can restrict to
components reached by the generators below. There are no order comparisons
between different components.

Copy just the $m$ flags, including $m_f$, from the position.
Put $D_j^h$ and the $g$ bits of $\gamma$ up to $j$ except at
$d$. A free checker bears all $R_{b,b'}$. A genuine checker
bears those with $b=\lambda_i(\gamma)$ and, if $\gamma+1<L$,
$b'=\lambda_i(\gamma+1)$. Here we identify words with their
numerical addresses. All other ordinary letters are false.

The following edges preserve the mode and prefix of the position.
All choices of $\gamma$ are allowed on entry.
\begin{enumerate}
\item From any position of $C_i$ with $r\ge n$, enter genuine
checkers of phase $h_i$ at every index $j$.
\item For $0<r<n$, enter free checkers of phase $h_i$. At $j=1$
use cap $r$ without omission. For $j>1$ use cap $n$ and omit bit
$1$. These entries to the later indices are shortcuts.
\item From mode $O$ also enter free checkers of phase $1-h_i$ at
every index, with cap $n$ and no omission. From mode $S$ allow
these entries in both phases. These additional entries are
available even when $r=0$.
\end{enumerate}
A checker with $j=c$ has no outgoing edges. At $j<c$ one may
move to any $k$ with $j<k\le n$, keeping $i$, the phase and the
first $j$ bits of $\gamma$ and choosing the rest anew. If $c=n$
or $k=j+1$, keep the cap, omission and marker. Otherwise raise
the cap to $n$ and omit bit $j+1$ permanently. Thus a shortcut
out of a component with cap below $n$ can supply an arbitrary
later choice without ever completing an address.
The two lifts for checker edges follow from the identity on
positions and the upward closure of the allowed entry domains.

\smallskip\noindent
\emph{Interpreting the names.}
Give $\bx G$ truth everywhere. Give the name of a flag box
$\bx p$ truth wherever $p$ holds and at every checker with
$j=c$. Give each diamond name truth if a generating edge
witnesses its operand. Make just the following additions, all
at budget zero.
\begin{enumerate}
\item At $C_B$ add the name of $\di(M\land W)$ in modes $O,S$,
and add all $Q_{h_B,k,v}$ throughout the component.
\item At a checker with $j=c<n$, add all $Q_{h,k,v}$ with $k>j$.
\end{enumerate}
These assignments persist by the lifts and the description of
the added truth sets. Every positive-budget machine position offers a
witness for either value at every index in its own phase. A
nonterminal checker offers either value at any later index.
A test $Q_{h,k,v}$ examines only its index tag and the bit at
that index, so an omission earlier in the word is harmless.

\begin{lemma}\label{lem:checklong}
With these assignments $G^\#$ holds everywhere and the pointwise
edge conditions hold on the transitive closure of the generators.
\end{lemma}
\begin{proof}
First check $G^\#$. The flag clauses hold by construction.
Every machine position satisfies $W$, since each point missing
$t$ has the active $O_\varnothing$ as a future still missing $t$.
At positive budget each active position has a machine successor
satisfying $M\land W$. At zero budget the addition supplies this
name. Among active points only $O_\varnothing$ misses $t$.
Its only possible machine target is the next $I_\varnothing$,
where $t$ fails and the phase is opposite. The clauses of
\eqref{eq:machine} follow.

Whenever $L_j$ holds and $f_j$ fails for $j<n$, the mode is $O$
and the prefix has length exactly $j$. Extending it by the
prescribed bit gives \eqref{eq:ma}. The uniqueness requirement
for $V$ holds outside $S$, and in $S$ both escape flags hold.
For \eqref{eq:passing} the only case to inspect is a completed
outgoing sample. Its only possible machine target is the same
incoming sample at the next component. This target misses $z_I$,
and the two stored pairs agree on their shared number.

The address choices in \eqref{eq:gpath} follow from the generators
or the added names. A genuine final checker can display an
allowed pair by the increment criterion, taking $b'=00$ at the
last address. A free checker can always display $(01,00)$.
For \eqref{eq:readout} a true diamond name has a generator witness.
The comparison forces $j=n$, no omission, and the specified
relation between the two complete addresses. Outside mode $S$,
a checker of the machine's own phase with all these properties
must be genuine. Indeed, a short cap stops before $n$, while
every shortcut from the short construction has a missing bit.
Hence the displayed letter agrees with the stored one. In mode
$S$ every letter is present. The verification applies at all
futures, so the implications hold throughout.

For the edge conditions, flags pass forward, terminal checkers
have no outgoing edges, and $G^\#$ holds everywhere. This deals
with the boxes. A diamond operand at the target gives the name
at the source directly. To pass a diamond \emph{name} back, first
suppose it comes from a second generating edge. We check that
the two-edge demand can be met at the first point.
\begin{itemize}
\item A first edge that is a loop changes nothing. Two machine
steps require the original source to be spent. Its loop supplies
every possible machine demand, since it carries both phases,
$t,z_I$, all $V$ letters and $W$.
\item After a machine step followed by entry to a checker, the
source can enter a free checker of the requested phase with no
omission. Indeed, an outgoing source reaches only the incoming
mode of the next component, which offers only the opposite
phase. A spent source admits both phases. The sample prefix is
unchanged, so copying the chosen word reproduces any readout,
as well as any requested choice.
\item After entry followed by a checker step, or after two checker
steps, a choice at the final index is supplied directly. For a
readout the final checker must have cap $n$ and no omission.
Consequently the path used neither a short cap nor a shortcut
from such a cap. One can go directly to that final checker,
since its word agrees with every prefix retained along the path.
\end{itemize}
It remains to pass back the added names. A machine predecessor
of an active point of $C_B$ is spent and witnesses $\di(M\land W)$
by its loop. For a choice added at $C_B$, any predecessor in
the previous component has free entries of the requested phase.
A loop preserves the name. For a choice added at a checker with
$j=c<n$, its predecessor can go directly to the later index with
the specified bit, using a shortcut if necessary. This proves
all diamond clauses on generators. Iterating the forward and
backward clauses yields the pointwise conditions on the entire
transitive closure.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:exact}]
Both lifts hold for the transitive closure by composition.
They survive deletion as in Lemma~\ref{lem:budget} because budgets
are constant along intuitionistic extensions. Every generating
edge from a positive-budget source is retained. In particular
a step within a short cap decreases the budget by one, and a
shortcut from it goes to infinite budget.

All true diamond names at positive budget have generating witnesses.
A missing flag box can be refuted by entering a checker at the
first index, or advancing a nonterminal checker by one index.
Either step leaves the sample flags unchanged. For a missing
chosen bit, choose the opposite value if its index is being
introduced. Otherwise the flag stays absent, including at a
permanent omission. These are all the witness obligations.
Lemma~\ref{lem:budget} gives $E_B$ throughout $C_0$.
At $I_\varnothing$ of $C_0$ the antecedent of $\Psi_n^\#$ holds
while $t$ fails. This gives failure at $B$, and the increment
argument gave success at $B+1$.
\end{proof}

\begin{remark}
The mechanisation uses natural numbers to represent prefixes,
so different representatives of the same visible bits may occur.
The proof only inspects the visible prefix and its extensions up
to length $n$. The finite presentation above suppresses the
unused suffixes. Independently, the finite model property of
IPL gives a finite rooted counterexample to every earlier test.

For $n=1,2$ the first successful budgets are $4$ and $17$.
A separate finite enumeration, using lists of selected indices
for the short checks, gives $150$ and $3878$ distinct coordinates
respectively. Lean checks these counts. The supplementary program
\texttt{ik-round-check.py} checks the local conditions, frame
lifts and budget witnesses of these two finite examples at
budgets $3$ and $16$. The general proof is independent of this
program. The delay concerns this iteration and gives no time
lower bound on arbitrary decision procedures.
\end{remark}


\clearpage

\begin{thebibliography}{99}

\bibitem{CKS}
A.~K. Chandra, D.~C. Kozen and L.~J. Stockmeyer,
\emph{Alternation}, J. ACM \textbf{28} (1981), no.~1, 114--133.
\doi{10.1145/322234.322243}.

\bibitem{Chlebus}
B.~S. Chlebus, \emph{Domino-tiling games},
J. Comput. System Sci. \textbf{32} (1986), no.~3, 374--392.
\doi{10.1016/0022-0000(86)90036-X}.

\bibitem{Lean}
L.~de Moura and S.~Ullrich,
\emph{The Lean 4 theorem prover and programming language},
Automated Deduction (CADE 28), Lecture Notes in Comput. Sci.,
vol.~12699, Springer, 2021, 625--635.
\doi{10.1007/978-3-030-79876-5_37}.

\bibitem{FD}
D.~Fern\'andez-Duque,
\emph{Fine selection for intuitionistic modal logic},
preprint, 2026. \arx{2609.27078}.

\bibitem{FS}
G.~Fischer Servi,
\emph{On modal logic with an intuitionistic base},
Studia Logica \textbf{36} (1977), 141--149.
\doi{10.1007/BF02121259}.

\bibitem{GO}
H.~Gao and N.~Olivetti,
\emph{Taming complexity in intuitionistic modal logic: the case of
FIK and its shallow calculus}, Advances in Modal Logic 2026,
Electron. Proc. Theor. Comput. Sci. \textbf{447} (2026), 407--426.
\doi{10.4204/EPTCS.447.23}.

\bibitem{GKMM}
M.~Girlando, R.~Kuznets, S.~Marin, M.~Morales and L.~Stra{\ss}burger,
\emph{Intuitionistic S4 is decidable}, 38th Annual ACM/IEEE Symposium
on Logic in Computer Science (LICS 2023), IEEE, 2023, 1--13.
\doi{10.1109/LICS56636.2023.10175684}.

\bibitem{GKMS}
M.~Girlando, R.~Kuznets, S.~Marin and L.~Stra{\ss}burger,
\emph{A decision procedure for intuitionistic modal logic IS4 (and IK4)},
preprint, 2026. \arx{2609.24922}.

\bibitem{Kurahashi}
T.~Kurahashi, \emph{Lyndon interpolation property for extensions
of $\mathbf{S4}$ and intermediate propositional logics},
J. Symbolic Logic, First View (2025), 1--33.
\doi{10.1017/jsl.2025.10091}.

\bibitem{Ladner}
R.~E. Ladner, \emph{The computational complexity of provability in
systems of modal propositional logic}, SIAM J. Comput. \textbf{6}
(1977), no.~3, 467--480. \doi{10.1137/0206033}.

\bibitem{LM}
F.~Laroussinie and N.~Markey,
\emph{Quantified CTL: expressiveness and complexity},
Log. Methods Comput. Sci. \textbf{10} (2014), no.~4, article~17.
\doi{10.2168/LMCS-10(4:17)2014}. \arx{1411.4332}.

\bibitem{MMS}
S.~Marin, M.~Morales and L.~Stra{\ss}burger, \emph{A fully labelled
proof system for intuitionistic modal logics}, J. Logic Comput.
\textbf{31} (2021), no.~3, 998--1022. \doi{10.1093/logcom/exab020}.

\bibitem{Piazza}
M.~Piazza, \emph{A Kruskal decision procedure for intuitionistic
modal logic IK4}, preprint, August 2026. \arx{2608.10283}.

\bibitem{Pitts}
A.~M. Pitts, \href{https://www.cst.cam.ac.uk/~amp12/papers/intsoq/intsoq.pdf}{\emph{On
an interpretation of second order quantification in first order intuitionistic
propositional logic}}, J. Symbolic Logic \textbf{57} (1992), no.~1, 33--52.
\doi{10.2307/2275175}.

\bibitem{PS}
G.~Plotkin and C.~Stirling,
\href{https://www.tark.org/proceedings/tark_mar19_86/p399-plotkin.pdf}{\emph{A
framework for intuitionistic modal logics}}, Theoretical Aspects of
Reasoning about Knowledge (TARK 1986), Morgan Kaufmann, 1986,
399--406.

\bibitem{Savitch}
W.~J. Savitch, \emph{Relationships between nondeterministic and
deterministic tape complexities}, J. Comput. System Sci. \textbf{4}
(1970), no.~2, 177--192. \doi{10.1016/S0022-0000(70)80006-X}.

\bibitem{Schmitz}
S.~Schmitz, \emph{Complexity hierarchies beyond elementary},
ACM Trans. Comput. Theory \textbf{8} (2016), no.~1, article~3.
\doi{10.1145/2858784}. \arx{1312.5686}.

\bibitem{Simpson}
A.~K. Simpson,
\href{https://www.cs.cmu.edu/~fp/courses/15816-s10/papers/Simpson94.pdf}{\emph{The
Proof Theory and Semantics of Intuitionistic Modal Logic}},
Ph.D. thesis, University of Edinburgh, 1994.

\bibitem{Statman}
R.~Statman, \emph{Intuitionistic propositional logic is polynomial-space
complete}, Theoret. Comput. Sci. \textbf{9} (1979), no.~1, 67--72.
\doi{10.1016/0304-3975(79)90006-9}.

\bibitem{Strassburger}
L.~Stra{\ss}burger, \emph{Cut elimination in nested sequents for
intuitionistic modal logics}, Foundations of Software Science and
Computation Structures (FoSSaCS 2013), Lecture Notes in Comput. Sci.,
vol.~7794, Springer, 2013, 209--224.
\doi{10.1007/978-3-642-37075-5_14}.

\end{thebibliography}
\end{document}